\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage{array,booktabs}
\usepackage[margin=23mm,footskip=11mm]{geometry}
\usepackage{microtype}
\UseMicrotypeSet[protrusion]{alltext-nott}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3]{hyperref}
\hypersetup{
  pdftitle={Sharp-Round Setup-Free Dealerless Signed Genesis and Mobile Quantum-Threshold Signatures from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Distributed key generation, threshold signatures, and round complexity},
  pdfkeywords={plain LWE, dealerless DKG, adaptive security, proactive committee handover, quantum signing queries, round complexity}
}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint~#1}}

\title{Sharp-Round Setup-Free Dealerless Signed Genesis and Mobile Quantum-Threshold Signatures from Plain LWE}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}\kern.12em.}\and Peiwei Wu}
\date{2027-01-02; revised 2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
We construct dealerless signed genesis and mobile quantum-threshold signatures from
polynomial-modulus plain decisional LWE without trusted setup, random oracles, NIZKs,
or noise flooding. With authenticated broadcast and reliable confidential links, exact
and computational genesis use at most $5$ and $3$ sends for $N\ge5f+1$ ($7$ and $5$
for $N\ge4f+1$), simulating adaptive exposure without live erasures. For $N\ge5f+1$
and $f\ge2$, three sends match our unbiased-generation lower bound for deterministic
public readers and arbitrary controllers; efficient controllers need conditional tape
sampling from the first public slot.

Exact genesis preserves the unconditional bound $(64/11)|g(D_{\mathrm{ref}})|$ in one
pass; computational genesis adds at most $J_*|g(D_{\mathrm{gen}})|$, with LWE giving
negligibility. Coherent share queries use fresh capacity-one preparations, preserving
subnormalized classical-path blocks without postselection, cloning, or rewinding.
Five-stage handover identifies aborts, yet one withheld mandatory seal halts completion
after formation. High honest delivery, agreement, final-honesty scoring, and final
exposure after a prospective outcome exclude constant-send unbiased selective-abort
P2P generation as $f$ grows. Signing takes one board send on an agreed view or two
when nonce mode fixes the message post-batch; when two honest recipients agree on exact
ordered bytes with one controllable required signer, fresh final response, and small
failure/collision terms, P2P bounds are tight at two and three sends.
\end{abstract}

\clearpage
\begingroup
\footnotesize
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{.42em}\noindent
  \hbox to \linewidth{\bfseries\@tempdima=1.75em\relax#1\hfil #2}\par}
\renewcommand*\l@part[2]{%
  \addvspace{.85em}\noindent
  \hbox to \linewidth{\large\bfseries #1\hfil #2}\par\smallskip}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction, main results, and related work}\label{sec:1}

Consider six participants sharing a signing key, with any two able to sign and one participant allowed to deviate. The first signed record must be created before a later handover can be judged. This instance isolates two timing questions: how many synchronous sends initialize the record, and what remains possible when a required signer withholds a seal as the committee changes?

The concrete choice $N=6$, $f=1$ and $t=t'=2$ is the smallest instance with a positive fault budget in the range $N\ge5f+1$. Exact genesis initializes the roster in five synchronous sends, computational genesis in three. Each honest position receives a blinded opening and the genesis signature on a fair dealer tape, even when the controller chooses whom to expose after seeing earlier sends. Every live record remains available on exposure.

During handover, an outgoing quorum $O=\{1,2\}$ transfers authority to a disjoint six-person committee. If an incoming member omits its head, the child cannot lock even with all six old holders honest. Conversely, if old holder~$2$ acts honestly through lock and omits its seal, all six new heads have formed. The child remains authorized, but its offline certificate is incomplete and service halts. These cases separate share delivery, history authorization and certificate completion.

\subsection{Main lifecycle theorem and scope}\label{sec:1.1}
The game includes failures before lock and halts after lock, without conditioning on successful
transfers. The signed inequalities in (1) are unconditional, and a sufficient condition for
negligibility is plain decision-LWE security~\cite{Reg09} allowing the reductions' polynomial overhead
and the same advice, including quantum auxiliary input when available to the adversary.

\medskip\noindent\textbf{Theorem 1 (End-to-end lifecycle).}\label{thm:1}
Fix the sizes, clock, signing mode, channels, exposure rule, and mobile game of
\S\S\,\ref{sec:2}--\ref{sec:4}. Take any polynomial sequence of administrative proposals, with
arbitrarily many sequential successes within that clock. The adversary is any efficient
interactive quantum machine with an arbitrary initial auxiliary state independent of the fresh
honest randomness; a reference register entangled with it is allowed. Write $N$ for the initial
roster size and $0\le f<t\le N$. With an authenticated synchronous ideal board and confidential
authenticated point-to-point links, the following upper bounds hold in synchronous sends,
counting all private communication.

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & \multicolumn{2}{c}{\textbf{Signed genesis}} & \multicolumn{2}{c}{\textbf{Threshold signing}} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
\textbf{Initial roster} & \textbf{Exact} & \textbf{Computational} & \textbf{Agreed view} & \textbf{Preliminary nonce} \\
\midrule
$N\ge 5f+1$ & $5$ & $3$ & $1$ & $2$ \\
$N\ge 4f+1$ & $7$ & $5$ & $1$ & $2$ \\
\bottomrule
\end{tabular}
\end{center}

Both genesis protocols deliver to every honest participant for every allowed deviation, with an
exactly unbiased dealer tape. The exact protocol implements any three-stage finite-tape dealer
of the form in \S\,\ref{sec:5}. The computational protocol implements any fixed polynomial-clock
finite-tape sampler in one private stage after qualification. As proved in Part~II, the
three-send count is optimal for $f\ge 2$ under the same exact unbiased public-law guarantee
against arbitrary deviations with a deterministic public reader, and remains optimal for
negligible bias against efficient controllers when the first broadcast batch is privately
initiated or efficiently conditionally samplable.

The generated public data comprise the actual signed genesis and all raw projected signing
trials; only the genesis structure and its signature enter the verification file. There is no
online dealer, common reference string, public-key infrastructure beyond the specified
authenticated channels, noninteractive proof system, or random oracle. Transfers in Theorem~1
use the five administrative stages of \S\,\ref{sec:3.2}. All honest incoming heads have formed
at every lock, including a lock followed by a seal failure; a failure either prevents lock or
leaves the locked structure authorized and halts service, with deterministic public attribution.

Write $p_{\mathrm{real}}$ for the probability of the joint security failure event $\mathsf{Bad}$
of \S\,\ref{sec:4.2} under either genesis compiler, and $p_{\mathrm{ref}}$ for that probability
under the reference dealer with the corresponding simulated controller. For a decision algorithm
$D$, write $g(D)$ for its signed acceptance probability on the plain LWE decision law of
\S\,\ref{sec:2.2} minus that on uniform responses. There are forward, single-execution reductions
satisfying
\[
\begin{array}{ll}
\text{Exact:}&p_{\mathrm{real}}=p_{\mathrm{ref}}\le(64/11)\,|g(D_{\mathrm{ref}})|,\\[4pt]
\text{Computational:}&p_{\mathrm{real}}=p_{\mathrm{ref}}+J_*\,g(D_{\mathrm{gen}})
\ \le\ (64/11)\,|g(D_{\mathrm{ref}})|+J_*\,|g(D_{\mathrm{gen}})|.
\end{array}
\tag{1}\label{eq:1}
\]
Here $J_*$ rounds the unrolled dealer wire count up to a power of two. Both generation
comparisons hold more generally for \emph{any} efficient final binary test on the continuation,
including a private audit of the dealer tape. The constant $64/11$ pertains to the specific
security event $\mathsf{Bad}$; no factor multiplies it on account of generation, epoch count,
corruption sets, or coherently superposed query addresses. Decision sample counts and a
single-input combined decision algorithm are given in \S\,\ref{sec:7} and \S\,\ref{sec:13}.
Negligibility of \eqref{eq:1} requires precisely that the specified plain decision-LWE rows are
indistinguishable for the same computational resources and advice model as the adversary (in
particular, arbitrary nonuniform quantum auxiliary states correspond to auxiliary-input plain
LWE; nothing here derives nonuniform hardness from uniform hardness).

\subsection{Summary of handover and communication boundaries}\label{sec:1.2}

Table~\ref{tab:bounds} gives the hypotheses for the bounds in Part~II.
Only the computational construction at $N\ge5f+1$ attains the three-send generation bound.
The handover result concerns the named roles in \S\,\ref{sec:3.2}. A different authorization
rule can change whether a missing participant prevents completion.

\begin{table}[h]
\centering
\small\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}L{.46\linewidth}L{.18\linewidth}L{.30\linewidth}@{}}
\toprule
\textbf{Task and interface hypotheses} & \textbf{Lower bound} & \textbf{Attainment or scope} \\
\midrule
Guaranteed completion of unchanged mandatory-seal handover with one silent required role ($f\ge 1$)
  & No finite bound & Omission forces failure. Honest required roles suffice for success (\S\,\ref{sec:15}) \\\addlinespace[.35em]
Unbiased public-reader generation, arbitrary controllers, ideal board, $f\ge 2$
  & $3$ sends & $3$-send generator at $N\ge 5f+1$ with exact output law (\S\,\ref{sec:7}, \S\,\ref{sec:16}) \\\addlinespace[.35em]
Same, efficient controllers and efficiently conditionally samplable first board batch ($f\ge 2$)
  & $3$ sends & Same $3$-send generator with private first batch (\S\,\ref{sec:7}, \S\,\ref{sec:16}) \\\addlinespace[.35em]
Unbiased P2P release with selective abort, high honest delivery, agreement, final-honesty scoring and the last exposure cut of \S\,\ref{sec:17}
  & Unbounded as $f$ grows & Quantitative bound in \S\,\ref{sec:18} \\\addlinespace[.35em]
Board signing on an agreed view or with message choice after the nonce batch
  & $1$ and $2$ sends & Public combiner (\S\,\ref{sec:4.1}, \S\,\ref{sec:19}) \\\addlinespace[.35em]
P2P signing with two honest recipients and one controllable required signer, fresh final response, exact ordered bytes
  & $2$ and $3$ sends & Full-vector echoes at small failure and collision probabilities (\S\,\ref{sec:19}) \\
\bottomrule
\end{tabular}
\caption{Signing bounds assume a fixed quorum and no preissued response.}\label{tab:bounds}
\end{table}
\clearpage
\subsection{Related work and positioning}\label{sec:1.3}

A three-send generation protocol must do more than sample a public key. It must deliver
the matching private openings, account for the genesis signature's public trials, and
explain every live record if the controller later exposes a participant. These obligations
distinguish our comparison with a dealer from a count of rounds for a single computation.

\medskip\noindent\textbf{Sharing and multiparty computation.}
Ben-Or, Goldwasser and Wigderson~\cite{BGW88} give perfect multiparty computation (MPC)
with active faults below one third. Ishai and Kushilevitz~\cite{IK00,IK02} introduce
degree-three randomizing-polynomial encodings for constant-round secure computation,
which we use in \S\,\ref{sec:5.1} for each private dealer stage. Gennaro et~al.~\cite{GIKR01}
count rounds in the sharing phase of verifiable secret sharing (VSS) separately from
reconstruction and study secure multicast as a distinct task. Damg\aa rd and
Ishai~\cite{DI05} give constant-round MPC using distributed garbling and a black-box
pseudorandom generator. Their plain-model Theorem~3.3 tolerates an adaptive malicious
adversary below one third.
Applebaum, Brakerski and Tsabary~\cite{ABT19} reduce malicious MPC to quadratic computation.
Their three-round protocol with guaranteed delivery for $f<N/4$ is perfect for
$\mathrm{NC}^1$ and extends computationally to polynomial-time functions using one-way
functions. With private channels and broadcast, Applebaum, Kachlon and Patra~\cite{AKP20}
obtain perfect active security in four rounds for $f<N/3$, with cost polynomial in
formula or branching-program size. Their lower bound rules out three rounds for some
functions when $N/4\le f<N/3$ and security must be perfect.

\medskip\noindent\textbf{Distributed key generation.}
Pedersen~\cite{Ped91} gave the first dealerless discrete-logarithm threshold
key-generation protocol; Gennaro et~al.~\cite{GJKR99} analyze bias in that construction
and prove uniformity for their New-DKG protocol, and Canetti et~al.~\cite{CGJKR99}
initiated the study of adaptive security for threshold cryptosystems and DKG.
Bacho and Loss~\cite{BL22} prove adaptive security
of threshold BLS under an oracle-aided algebraic simulation condition on DKG.
Following Cleve's classical impossibility of unbiased coin flipping without an honest
majority~\cite{Cle86}, Katz~\cite{Katz23} rules out one-round statistical unbiasedness
even with setup in the honest-majority setting and gives two-round protocols under
several assumptions, including a random-oracle construction. Computational security can allow a
pseudorandom public key where statistical unbiasedness would require a stronger guarantee. Ek, Melissaris and Roy~\cite{EMR26} prove adaptive
UC security without erasures for discrete-logarithm DKG. Their three-round delivery
guarantee uses an honest majority and synchronous delivery, with public-key infrastructure,
broadcast and a random oracle in the model.
Theorems~C and~D below concern a deterministic public reader. For efficient controllers,
the way the first board batch is generated matters to the lower bound.

\medskip\noindent\textbf{Signing latency and key distribution.}
Bendlin, Krehbiel and Peikert~\cite{BKP13} gave early threshold lattice signature
protocols by sharing a lattice trapdoor.
Boneh et~al.~\cite{BGGJKRS18} already obtain single-round threshold signing from LWE
via threshold fully homomorphic encryption. Their basic construction begins with trusted
key sharing. Agrawal, Stehl\'e and Yadav~\cite{ASY22} reduce flooding and study both
partial adaptivity in the random-oracle model and adaptive security with preprocessing.
Damg\aa rd et~al.~\cite{DOTT21} give two-round $n$-out-of-$n$ signing and multisignatures.
G\"ur, Katz and Silde~\cite{GKS24} use threshold homomorphic encryption for two-round
$t$-out-of-$n$ signing with distributed key generation and static corruptions.
For Schnorr signatures, FROST~\cite{KG20} separates nonce commitments from the
message-dependent responses, allowing the first round to be preprocessed, and
Katsumata, Reichle and Takemure~\cite{KRT24} develop round-efficient adaptively secure
threshold signatures.

Threshold Raccoon~\cite{dPKMMPS24} gives practical threshold signing from standard
lattice assumptions, extended with an efficient identifiable-abort protocol in Unmasking
TRaccoon~\cite{dPKNRT25}.
Espitau, Niot and Prest~\cite{ENP24} obtain robust lattice key generation and robust
threshold signing with noise flooding. Olingo~\cite{GHKSS25} supports noninteractive
online signing after preprocessing. It uses proofs for identifiable abort in signing,
while its short DKG can abort without identifying a culprit.
Hermine~\cite{Hermine26} combines partially noninteractive signing, identifiable abort and
proactive security. The paper assumes dealer generation. The NIST preview also describes
distributed generation and assigns refresh to a trusted dealer.
In the two-round lattice setting, Chairattana-Apirom, Tessaro and Zhu~\cite{CTZ24} study
partially noninteractive threshold signing, Ringtail~\cite{BKLTTT25} gives practical
two-round signing from LWE, and TalonG~\cite{GTJLLLWY26} focuses on bandwidth-efficient
two-round signing. Alongside Tweed~\cite{JTWZ26} and the partially noninteractive scheme
Oriole~\cite{JWZ26},
Chairattana-Apirom, Huang and Tessaro~\cite{CHT26} give compact, adaptively secure
two-round signing in the random-oracle model under module-LWE and module-SIS, leaving
DKG open for their scheme. Liu et~al.~\cite{LGLQ26} use single-column dual simulation
for compact two-round signing under static corruption, trusted distribution and classical
random oracles. Fadavi, Jao and Jaques~\cite{FJJ26} obtain identifiable abort from
one-way functions using a Lamport variant and Merkle trees. A bulletin board coordinates
the message and one-time key index. Our parameters are asymptotic. Already at $n=64$,
$w=142$ and $P=4{,}943{,}872$.

\medskip\noindent\textbf{Changing committees.}
Herzberg et~al.~\cite{HJKY95} renew shares periodically and erase old shares, and
Herzberg et~al.~\cite{HJJKY97} extend this proactive paradigm to threshold public-key
and signature systems. Mobile and dynamic-committee proactive secret sharing, such as
MPSS~\cite{SLL10} and CHURP~\cite{MZLWZJS19}, further transfer shares across changing
committees.
Deligios, Goel and Liu-Zhang~\cite{DGLZ23} give perfectly secure maximally fluid MPC
with guaranteed output delivery below one third corruption in each committee.
Participants may leave after a single round. Our handover rule binds the child to
specific old signers even after its incoming shares have arrived.
Wang et~al.~\cite{WTCCZ26} change rosters and thresholds while preserving a Schnorr key,
with a proactive signing result under the one-more discrete-logarithm assumption in
the random-oracle model. Cho et~al.~\cite{CLKJK26} charge even aborted attempts that
release update records. Their blockchain ledger persists across aborts. Here the exposure
budget attaches to each incarnation from its formation through retirement.
Arlynx~\cite{Arlynx26} studies when a BFT committee may sign an outcome, distinguishing
vote-attached signing from signing after a decision.

\medskip\noindent\textbf{Coherent queries.}
Boneh and Zhandry~\cite{BZ13} count distinct message--signature pairs after quantum
signing queries. Alagic et~al.~\cite{AMRS20} ask for a valid authenticator in a randomly
blinded part of the message space. Here each call prepares fresh signing shares and
can cover at most one distinct demand, even if the query superposes several addresses.

\subsection{\texorpdfstring{F\kern.05em r}{Fr}om a dealer to mobile committees}\label{sec:1.4}

In the single-dealer construction of Wu and Peng~\cite{WP27dealer}, an honest dealer
distributes the initial shares. Here the initial roster must generate a signed public
history along with those shares. A later transfer keeps the verification key fixed and
changes which positions can act under it. A child may be authorized at lock even though
a missing seal prevents the production of a certificate that an offline verifier will accept.

Sections~\ref{sec:2}--\ref{sec:4} specify the reference experiment.
Sections~\ref{sec:5}--\ref{sec:7} replace its dealer and
\S\S\,\ref{sec:8}--\ref{sec:13} bound the joint failure probability.
Section~\ref{sec:14} isolates the missing-seal question used in
\S\,\ref{sec:15}. The remaining sections treat generation and signing over the two
communication models.

\clearpage
\part*{Part I: Protocols and End-to-End Quantum Security}
\addcontentsline{toc}{part}{Part I: Protocols and End-to-End Quantum Security}

\section{Resources, parameters and elementary bounds}\label{sec:2}

\subsection{Execution}\label{sec:2.1}

One send is a synchronous batch. An honest activation creates an atomic bundle from earlier closed batches, its current classical state and fresh private coins. Its board posts are irrevocable. A corrupt recipient can obtain its private packets at send time. A rushing controller can see the available packets before acting. Each board slot has an authenticated source, order, layout and deadline, with visible absence. Private delivery between honest endpoints is reliable. Self-delivery is local. The channels transport classical data. Keys for channel authentication are outside the signature computation. The parties have no initially correlated private data. There is one generation without restart.

Permanent exposure of a live role reveals all its classical work to date, including original bytes, failed attempts, coins, sent and received traffic, pending handles, raw signing trials and any unused reserved randomness. Sample fresh randomness at the activation using it unless explicitly reserved. There is no live erasure. An activation already completed stands. Exposure is allowed between any two activations. Count distinct positions throughout the lifetime, beginning before private formation, ending only at retirement. The initial cap $f$ extends through outgoing transfers. For each subsequent incarnation of size $m$ and threshold $t_m$, the proof permits a separate cap up to $t_m-1$, hence covers $f$ whenever $f<t_m$. Each proposed incarnation has its own cap, even on a failed attempt. No uncharged access to either of two overlapping states is allowed. Reused names require isolated records and secure recovery. Retirement makes the honest private records of that incarnation inaccessible, including its copies of past traffic and generation history. A live counterpart retains its own records, available on charged exposure of that counterpart. Exposed parties may keep all their data. Private judge copies never become available through exposure.

Administrative attempts are serialized. Signing uses a single active history. At cutover drain or cancel sessions by agreement, charging all responses already made. No service runs while sealing. The adversary retains its memory across everything. A quantum caller's registers always belong to it.

\subsection{Common sizes}\label{sec:2.2}

Fix a polynomial bound $N_{\max}$ on committee sizes. A common polynomial size $n\ge\max(64,\lambda,N_{\max})$ is fixed in the security parameter and public sizes. When a size has already been fixed, the same $n$ is retained. The new generation has no additional batch-size test. Write $\ell(u)=\lceil\log_2 u\rceil,\ d_2(u)=2^{\ell(u)},\ r(u)=\lceil\sqrt u\rceil,\ l=\ell(n),\ d_*=l^2$. For a candidate integer $w\ge8l$ put
\[
\begin{gathered}
q=2^w,\quad g=nw,\quad a=4n,\quad h=4g,\quad M=(n+1)w,\quad E_0=n^2,\\
L=8h,\quad k=32M,\quad u=\ell(16n^2+1),\quad P=Lu,\quad \delta=2^{-g},\\
B=d_2(8MP),\quad B_J=d_2(128h^2),\quad s=256M\,r(kP),\\
T=4g,\quad C_0=T(8nM+E_0),\quad \Delta=d_2(16ksC_0),\quad T_o=10(a+1)(P+1)(g+1),\\
X=2B\,2^u,\quad Z=(4n^2+8n+4)X,\quad U_\mathrm{rel}=r(L+10h)\max\{Z,2B_J,2(d_*+2)\}.
\end{gathered}
\]
The selected width is the first one satisfying
\[
q\ge\max\{4B\Delta,\ 4E_0M^2T_o,\ 4096nU_\mathrm{rel}\}.\tag{2}\label{eq:2}
\]
The subscript on $E_0$ distinguishes the error bound from a number of epochs. There is one modulus for the decision comparisons, garbling and signing. Two auxiliary fields serve interpolation only.

\medskip\noindent\textbf{Lemma 2.}\label{lem:2} The search is polynomial, $q=\Theta(n^8 l^{17/2})$, $g\ge3072,\ M\le2g,\ d_*\le n\le g/8,\ u\le3l,\ k\le P\le g^2$.

\medskip\noindent\textbf{Proof.} For $l=6,7$ the bound on $l^2$ follows from $n\ge64$, and for the next intervals use $(l+1)^2\le2l^2$ and their lower endpoints. Since $16n^2+1\le2^{2l+5}$, $u\le2l+5\le3l$. Now $P=32gu,\ 32u\le g$ and $u\ge2$. For $w=\Theta(l)$ one has $M=\Theta(g), P=\Theta(gu), B=\Theta(g^2u), s=\Theta(g^2\sqrt u), C_0=\Theta(ng^2)$. Rounding up changes these orders by bounded factors. The three terms on the right of (2) have orders $ng^7u^{3/2},n^3g^4u,n^5g^{5/2}u$, respectively. Thus $8l+\lceil c\log_2 l\rceil$ suffices asymptotically for a large absolute $c$, and exponential growth beats the polynomial in $w$ for every fixed smaller $n$. The first term dominates and is already $\Omega(n^8l^{17/2})$ at $8l$. Failure at the preceding width for large $n$ bounds $q$ by twice the same order. The first widths for $64,128,256,1024$ are $142,151,160,177$.\hfill$\square$

One plain decisional LWE~\cite{Reg09} input of length $m_\mathrm{dec}$ consists of independent uniform columns $\alpha_j\in\mathbb Z_q^n$ and responses $\alpha_j^T v+e_j\bmod q$ for one uniform independent $v$. An error is the sum of $n^2$ independent differences of fair bits, independently across rows. Complementing the subtracted bits gives $\mathrm{Bin}(2n^2,1/2)-n^2$, with absolute bound $E_0$ and variance $n^2/2$. The other law uses independent uniform responses. Columns are unconditioned. A matrix of genuine columns including responses has small residual under $\nu_v=(-v^T,1)$.

Write $\mathcal I_b=[-b,b)\cap\mathbb Z$, use centered residue representatives in $\mathcal I_{q/2}$, and write $|\cdot|_q$ for circular distance to zero. Following Micciancio and Peikert~\cite{MP12}, put $G_j=I_j\otimes(1,2,\ldots,2^{w-1})$ for the power-of-two gadget matrix. For a vector of height $j$, $[z]$ concatenates its unsigned low-bit-first expansions so $G_j[z]=z$. Apply this columnwise. Set $G=G_{n+1},\ v_\Delta=\Delta e_{n+1},\ v_*=(q/2)e_{n+1}$ with the last unit column.

Canonical injective encodings include the key version and signing mode, length-coded ASCII domain names, arity counts, increasing indices, matrix columns first, unsigned residues in $w$ bits and bounded integers by offset in minimum fixed width. A variable string $b$ has encoding $1^{|b|}0b$, including shortest binary nonnegative integers with a single zero for zero. The parser checks field order, lengths, unused codes, distinctness, membership, padding, array dimensions and full consumption before allocating from a count. Bad requests have a separate failure symbol. Generation uses fixed layouts, retaining malformed values as bytes, flagging them invalid and replacing them by zero for arithmetic unless otherwise specified.

\subsection{Sharing field and interpolation}\label{sec:2.3}

Let $p$ be the least prime above $\max(2,N_{\max})$. Then $p\le2n$. Here is an elementary justification. If $P_0(u)$ is the product of primes through integer $u$, induction gives $P_0(u)\le4^u$. Check 1 and 2, use the preceding odd integer at even $u>2$, and at $2b+1$ multiply $P_0(b+1)$ by at most $\binom{2b+1}b\le 2^{2b}$, since primes above $b+1$ divide the binomial and two central terms are equal. If no prime lies in $(v,2v]$, then
\[
4^v/(2v+1)\le\binom{2v}v\le (2v)^{\sqrt{2v}}4^{2v/3}.
\]
Indeed the largest term dominates the average. Counting multiples in factorials, each power of each prime contributes a floor difference zero or one, so each prime through $\sqrt{2v}$ contributes at most $2v$. Larger primes occur at most once and those above $2v/3$ through $v$ contribute zero. At $v=512$, $2v/3>\sqrt{2v}\log_2(2v)+\log_2(2v+1)$, and each term on the right divided by $v$ decreases thereafter by differentiation. Below 512 use $2,3,5,7,13,23,43,83,163,317,631$, primes by trial division with consecutive ratios below two. This also gives polynomial search.

Over a field, successive division by linear factors bounds the number of distinct roots of a nonzero degree-$d$ polynomial by $d$. Thus interpolation on $d+1$ different points $u_i$ is unique, and the basis polynomials $\prod_{j\ne i}(X-u_j)/(u_i-u_j)$ give existence. As in Shamir secret sharing~\cite{Sha79}, for a fixed constant and independent uniform coefficients of powers 1 through $t-1$, any $c<t$ evaluations at different nonzero points are independent uniform. The first $c$ columns of the positive-power evaluation matrix are an invertible interpolation matrix scaled by nonzero row factors. All compatible affine systems have equal fiber size, as each fiber is a translate of the kernel. These observations apply coordinatewise.

Positions $1,\ldots,m$ are taken over $\mathbb F_p$, and ordinary lifts in $[0,p-1]$ are denoted by bars. Draw a field element by at most $16g$ fresh $\ell(p)$-bit trials, taking the first below $p$ or zero on exhaustion. Failure per trial is at most $1/2$. Coupling to continued sampling costs at most $2^{-16g}$ per element. All field values are supported. Live trials remain available, with fixed independent suffixes for finite-tape circuits. Define
\[
v(y,r)=\bar y+pr,\quad r\gets\{0,1\}^L,\qquad C(y,r)=Hv(y,r).\tag{3}\label{eq:3}
\]
Each honest use of (3) draws an independent $r$. A valid opening is an integer vector in $[0,2p)^L$ with the specified image. Its reduction modulo $p$ and quotient recover $y,r$.

\section{The reference state machine}\label{sec:3}

\subsection{Key, records and genesis}\label{sec:3.1}

Sample independent uniform residue matrices
\[
H\in\mathbb Z_q^{a\times L},\quad J\in\mathbb Z_q^{a\times9h},
 \quad F\in\mathbb Z_q^{a\times h},\quad W\in\mathbb Z_q^{a\times4h}
\]
and the independent public evaluation matrices of \S\,8. Draw a uniform binary master $x$ of length $L$, and let $U=Hx$. The verification key contains these matrices, $U$, sizes, version, mode, initial roster and threshold. Only $U$ depends on $x$.

For a bit string $b$, prepend the minimum number of zeros to $b\,1\,0^{|b|}$ to get a multiple of $h$ bits. From $0^h$, update on each block $b'$ by $\sigma\gets[H(\sigma\Vert b'\Vert0^{L-2h})]$. Write $\mathcal H(b)$ for the final state. The trailing zero count fixes both lengths, so two different padded streams cannot be suffixes of one another. Equal digests on different inputs give a nonzero binary-vector difference in the kernel of $H$. Trace updates backwards until their inputs first differ. If no such step occurred the shorter stream would be a suffix.

Every local signature signs the exact encoding of key, operation, indicated structural context, indices and target $Y$ under that target. No signature bytes occur in the structural history. Write $\mathrm{Sign}(R,Y,y)$ for \S\,8 with $Hy=Y,\ \|y\|_\infty\le16n^2$. The reference dealer makes a degree-below-$t$ vector polynomial with constant $x$ and fresh independent positive-power coefficients in the capped field law. At position $i$ let $y_i$ be the evaluation and privately deliver $v_i=v(y_i,r_i)$. The public structure $\mathcal P_0$ has roster, threshold and $C_i=Hv_i$. Sign \textbf{genesis} on $\mathcal P_0$ under $U$ with $x$. Publish this signature and all the projected starts of \S\,8, including unused trials. The projections are extra public data outside the verification file. The reference dealer has no readable state thereafter. The hypothetical audit retains its tape.

\subsection{One administrative attempt}\label{sec:3.2}

A public agreed header $A$ fixes the active structural history $\mathcal P$, a fresh increasing attempt number at that parent, exactly $t$ outgoing positions $O$ and the proposed ordered distinct roster and threshold $1\le t'\le m'\le N_{\max}$. Repeating a roster is allowed, as is a disjoint replacement. Define
\[
a_i^O=\overline{\prod_{k'\in O\setminus\{i\}}\frac{-k'}{i-k'}},
 \qquad m_{jb}=\overline{j^b}.
\]
The ensuing five stages have separate deadlines. The image inverse $p^{-1}$ below exists modulo $q$ since $p$ is odd.

\begin{enumerate}
\item \textbf{Rows.} Old $i\in O$ forms $f_i(T')=a_i^O y_i+\sum_{b=1}^{t'-1}w_{ib}(T')^b$ with fresh field coefficients. Blind each coefficient and each cell $f_i(j)$ independently by (3), obtaining $v^w_{ib},v^d_{ij}$ with images $Z_{ib},D_{ij}$. These images form $R_i$. Set 
\[
z_{ij}=(a_i^O v_i+\textstyle\sum_b m_{jb}v^w_{ib}-v^d_{ij})/p,\quad
 Y_{ij}=p^{-1}(a_i^O C_i+\textstyle\sum_b m_{jb}Z_{ib}-D_{ij}).\tag{4}\label{eq:4}
\]
 Post $R_i$ and signatures under every $Z_{ib},D_{ij},Y_{ij}$, using their respective representatives. Distinguish \textbf{coefficient}, \textbf{cell}, \textbf{row quotient} and bind $A,i,R_i$ and the index. Send each cell opening privately to its recipient in the same activation.
\item \textbf{Complaints.} Every incoming $j$ posts a bit vector marking the missing or invalid private openings in order over $O$. Require its presence and shape.
\item \textbf{Repairs.} A marked sender posts the requested valid openings publicly, exactly for the requested cells. Check interval and image. Use the repair at a marked entry. A complaint alone is never grounds for blame.
\item \textbf{Sums and lock.} Every incoming $j$ reduces the sum of its checked openings $\tilde v_{ij}$ modulo $p$ to $y'_j$, takes a fresh $v'_j=v(y'_j,r'_j)$, $C'_j=Hv'_j$, and computes 
\[
z'_j=(\textstyle\sum_{i\in O}\tilde v_{ij}-v'_j)/p,\qquad
 Y'_j=p^{-1}(\textstyle\sum_{i\in O}D_{ij}-C'_j).\tag{5}\label{eq:5}
\]
 Post $C'_j$ and \textbf{head} and \textbf{sum quotient} signatures under $C'_j,Y'_j$, using $v'_j,z'_j$. Bind $A,(R_i)_{i\in O},j,C'_j$. When all checks pass, extend the parent by header fields, rows and the entire new image vector. This exact structural child $\mathcal P'$ is now locked and irrevocably authorized. Close parent signing.
\item \textbf{Seals.} Every $i\in O$ signs \textbf{seal} on $\mathcal P',i$ under its old $C_i$ with $v_i$. No signing request offers this operation. Require all $t$ authenticated seal posts. On success retire the old roles and activate the new ones with their retained histories, openings and common file. On failure halt without rollback, retry or child service and freeze the exposure sets. The lock persists.
\end{enumerate}

At a pre-lock failure retire that incoming incarnation. The parent remains live and keeps its whole history and exposure count. A later attempt uses a fresh header, rows, blindings and incoming incarnation. No other child can reach sealing at a locked parent. The offline file contains the genesis signature and each link's row, sum and seal signatures. Rebuild the prefixes, enforcing legal rosters and thresholds, header order with gaps permitted for failed attempts, the exact required signers, image arrays, computed quotient targets and all signatures. Store each extension once. Complaints are outside the file. There is no recency check.

\medskip\noindent\textbf{Lemma 3 (correctness and blame).} All honest required posts meet the public checks on every tape. A passing lock has a formed valid opening at every honestly posting head. A failed stage admits deterministic public attribution to a deviating activation. On an all-honest attempt from a consistent parent the new reductions lie on a polynomial of degree below $t'$ with constant $x$.

\medskip\noindent\textbf{Proof.} Equations (4) and (5) are integral by reduction modulo $p$. Their images follow by multiplication by $H$. Their respective absolute coordinate bounds are $2t'p+2$ and $2(t+1)$, both at most $16n^2$. The latter uses only the checked intervals, even with adversarial cells. Honest senders can repair every request. Reliable honest delivery and the complaint step ensure that after satisfactory repairs each honest recipient has the needed openings. Section 8 proves deterministic signing correctness including exhaustion. Induct from genesis to obtain the assertion about honest heads. On failure use the first failed required public slot in a fixed order, the stage, the failed check or authenticated absence. This cannot accuse an honest activation. A subsequent exposure changes no slot. A complete file passes precisely the same signature checks. Correctness of the field values for general malicious posts is a security event treated separately in \S\,11.

With honest posts the new polynomial is $\sum_i f_i$. Interpolation gives constant $x$. For exact field draws one fresh uniform positive-coefficient vector makes the sum uniform for any fixed independent other vectors. Capping costs at most $t(t'-1)L2^{-16g}$ for these draws at a fixed past. There is no assertion of this uniformity after a controller selects successful attempts. For $t'=1$ the positive list is empty and for $t=1$ the weight is one.\hfill$\square$

\section{Quantum signing and the joint event}\label{sec:4}

\subsection{Services}\label{sec:4.1}

The signing service uses the active history, a unique agreed session name and an ordered signing quorum $S$ of exactly $t$ positions. In nonce mode each member first posts a fresh $g$-bit nonce and stores a pending handle; that batch closes before the agreed message is fixed. Each member checks the common view, nonce and live handle, responds once and closes the handle. In agreed-view mode the message is fixed up front, nonce traffic is omitted, zero words occupy the view and nonzero nonce fields are rejected in oracle views. The mode is part of the key. The view $v$ encodes the session name, $S$, its ordered nonce list and message. Responses take one send in either mode. Failure closes the session with the same public judgment rule as \S\,3.

For width $b=|v|$ a preparation at $i$ draws independently for $1\le j\le b+h,\ c=0,1$
\[
X_{jc}\gets\{0,1\}^{b+4h},\qquad V_{jc}=\mathcal H(\mathsf{point},b,X_{jc}).
\]
Call $V$ the bank. Make signature $\sigma$ under $C_i$ with $v_i$ on \textbf{approve} with context $(\mathcal P,i,b,V)$. The signature generation reads the points only through $V$. Define
\[
z=v\Vert\mathcal H(\mathsf{body},\sigma),\qquad
 \omega=(V,\sigma,(X_{j,z_j})_{j=1}^{b+h}).\tag{6}\label{eq:6}
\]
Check syntax, $i\in S$, all sizes, the approval signature and every selected digest. A full signature concatenates structure and file, session name, set, transmitted nonces if present and the actual ordered contributions. The verifier uses the message to reconstruct the view, checks the complete file and all contributions. Honest signing succeeds by \S\,8 and the digest identities.

For a coherent call the caller supplies classical width $b$ backed by registers and a classical polynomial eligibility circuit fixed before the fresh coins. Prepare independently at every currently honest position, even when it has no eligible address. Intersect eligibility with honest membership, legal syntax, mode and $i\in S$. For a fixed preparation array $\mathcal B$ apply
\[
|i,v,z'\rangle\longmapsto |i,v,z'\oplus R_{\mathcal B}(i,v)\rangle ,\tag{7}\label{eq:7}
\]
using (6) at eligible addresses and failure elsewhere, with a success bit and canonical padding. Compute Boolean gates into clean targets by controlled XOR, add the answer and reverse the gates. This gives the permutation on every basis vector and hence its linear action on entangled inputs. No address, eligibility result or answer is measured. The classical log records history, width, preparations and eligibility. It never records a queried address. The same preparation is shared across all addresses at its position for this call alone. Although the fixed permutation is self-inverse, every new call uses a new independent array. There is no second access to an old permutation, including by inverse query. Disclosure returns the classical tapes, never a query register.

Board responses are singleton eligible basis calls preparing just their actual signer. They count even on later abort. An oracle view need only be syntactically legal, without a pending handle. Independent nonce preparation can also be implemented reversibly with fresh classical coins.

\subsection{What counts as failure of security}\label{sec:4.2}

Maintain the set of authorized structural prefixes through every lock, with lifetime exposure sets $I_{\mathcal P}$. Initial positions are dealer-formed. A later head is honestly formed if the recipient was honest at its atomic head post. The judge privately retains formation data. The adversary may interleave the above operations subject to \S\,2 and finally returns a classical list of typed objects. Reject malformed entries individually. Count $\mathsf{Bad}$ as the union of the following events.

\begin{enumerate}
\item A verifying full signature has an unauthorized structural history. Different file signature bytes alone do not change a history.
\item For valid full objects and valid standalone contributions with views at authorized histories, take demands $(\mathcal P,i,v,\omega)$ at positions outside $I_{\mathcal P}$. Remove exact duplicates. A demand is adjacent to each call at that history and width preparing this position and allowing this address. There is no injection of demands to adjacent calls, each \textbf{whole call} having capacity one. Distinct bytes at the same view count separately.
\item There is a binary preimage of $U$, a correct named bare field evaluation vector in $\mathbb F_p^L$ at an authorized never-exposed position, or a representative of infinity norm at most $X$ of an authorized head at such a position. Also count a different such representative at an honestly formed head even after exposure.
\item At an authorized history, the honestly formed evaluations and all supplied valid head openings in (3) do not fit a single polynomial of degree below its threshold with constant the actual $x$. Include duplicate points, and include the case of the honest data alone.
\end{enumerate}

These tests are efficient. Linear elimination checks consistency, and a bipartite matching is augmented along alternating paths until no augmentation remains. If a larger matching existed, the symmetric difference would contain a path with more edges of that matching, an augmenting path. No coherent domain is enumerated. For singleton calls a signature on a message with fewer than $t$ positions in the union of exposed and message-approved positions at that history has an unmatched demand or an unauthorized history. Ordinary cached-genesis signing is the honest board on a fixed quorum with no exposures. A fresh-message forgery has no adjacent call for that message at the initial history or uses an unauthorized history. Thus (1) implies ordinary existential unforgeability under chosen messages, and the stated stronger coherent counting property for share access.

Fix polynomial worst-case clocks on every comparison tape. Let $1\le Q\le2^{d_*}$ separately bound honest local signatures including all preparations and genesis, honest blinded images, scalar field draws, call widths, inspected record occurrences at locks and in verified final objects, calls, attempted transfers and returned entries. Bound all other input lengths and computation polynomially. One can enlarge the clock to account for simulation. The $Q$ restriction is eventually satisfied by every fixed polynomial and does not enter the real key. A count of $E$ successful transitions has $E\le Q$. None of these bounds counts possible superposed addresses.

\section{A short exact implementation of a finite-tape dealer}\label{sec:5}

The dealer reads an independent polynomial-length fair tape and emits public fields, a fixed-length string for each role and a private audit. The latter can be the tape itself. For the exact construction suppose its public outputs and private deliveries are obtained in $s_0$ stages. Each private stage is a polynomial-size, fan-in-two, logarithmic-depth Boolean circuit on the tape and earlier public data. Arbitrary polynomial-time public processing may intervene. Layouts and wiring are fixed with public arguments as inputs and lengths padded. Earlier public inputs are the unmasked logical fields of the dealer. For transport alone each private bit is XORed with a fresh basis bit of its owner's pad. These ciphertexts never enter the logical public computation, and the pad coins are separate from the audited dealer tape. The simulator has the public dealer fields in advance and can register an exposure privately to obtain that position's output. It withholds data from the controller until due. The continuation uses the dealer state, with the extra generation records readable on authorized exposure.

\subsection{The field, the encoding and the masks}\label{sec:5.1}

The construction uses $\mathbb K=\mathbb F_{2^\beta}$, $\beta=\ell(N+1)$, in a fixed polynomial basis with distinct nonzero evaluation nodes $\alpha_i$. It is obtained from a splitting field of $X^{2^\beta}-X$ by adjoining roots of irreducible factors successively via quotient fields. This polynomial has derivative one, and its roots form a field by Frobenius and inversion, of size $2^\beta$. Elements of degree $j<\beta$ over the binary field generate a field of size $2^j$, with $j$ dividing $\beta$ by multiplication of basis dimensions. They satisfy $X^{2^j}=X$ by the order of the nonzero multiplicative group. The sum of $2^j$ for $1\le j\le\lfloor\beta/2\rfloor$ is less than $2^\beta$, so some element has degree $\beta$. Enumerate binary monic polynomials and test divisibility through half the degree. This takes polynomial time since $2^\beta\le2(N+1)$.

A joint variable is the sum of the qualified suppliers' field constants. A fixed basis coordinate represents each tape bit. As a function of a field element it has a polynomial-size logarithmic-depth arithmetic formula, obtained by interpolation on $\mathbb K$ with balanced sums and products. The value is a bit even with arbitrary field contributions. Separate variables represent each bit and each owner-only output pad. Boolean gates are evaluated by multiplication, addition and addition of one for AND, XOR and NOT.

\medskip\noindent\textbf{Lemma 4 (encoding one stage).} Each bit admits a list of degree-at-most-three field outputs whose joint distribution can be sampled exactly from that bit alone with independent fresh randomness per bit.

\medskip\noindent\textbf{Proof.} Unfold the logarithmic-depth circuit per output. Bounded fan-in makes the formula polynomial-size. Represent leaves by weighted edges, addition by disjoint parallel graphs with new endpoints and unit connectors, and multiplication by series composition with a unit connector. Induction gives the formula as the sum of path products. In topological order the weighted adjacency $J_0$ is strictly upper triangular. With $T_0=I-J_0$, source and sink unit columns $e_s,e_t$, the bit is $z=e_s^TT_0^{-1}e_t$ since the inverse is the finite geometric sum. Entries of $T_0$ are affine in inputs.

Following the randomizing-polynomial representation of Ishai and Kushilevitz~\cite{IK00,IK02}, the proof draws fresh independent uniform upper unitriangular $D_0$, row $r_0$ and column $u_0$, with all free entries as joint field variables, and releases
\[
\begin{pmatrix}D_0&0\\r_0&1\end{pmatrix}
 \begin{pmatrix}T_0&e_t\\-e_s^T&0\end{pmatrix}
 \begin{pmatrix}I&u_0\\0&1\end{pmatrix}
 =\begin{pmatrix}A&b\\c&d\end{pmatrix}.\tag{8}\label{eq:8}
\]
Each entry has degree at most three. Multiplication gives $A=D_0T_0,\ b=A u_0+D_0e_t,\ c=r_0T_0-e_s^T,\ d=c u_0+r_0e_t$, so $d-cA^{-1}b=z$. For fixed inputs, right multiplication by $T_0$ permutes the upper unitriangular group. Conditional on $A$, the maps from $u_0,r_0$ to $b,c$ are invertible affine maps independently. Sample $A,b,c$ accordingly and set $d=z+cA^{-1}b$. The same argument holds conditional on all preceding public processing.\hfill$\square$

A supplier samples independent symmetric bivariate tables of degree at most $f$ \textbf{per variable}, one uniform coefficient per unordered exponent pair. The row at $i$ is $A_i(Y)=A(\alpha_i,Y)$, the axis $A(X,0)$. At least $f+1$ degree-$f$ rows agreeing at all pair crossings determine a unique symmetric table. Interpolate $f+1$ rows in $X$, observe equality with the transpose on their square grid and interpolate in both variables. Any additional row agrees on the chosen nodes.

For a set $C$ of $c\le f$ nodes put $\ell_C(X)=\prod_{i\in C}(1-X/\alpha_i)$. Given rows at $C$, the possible axis changes are exactly the degree-at-most-$f$ polynomials $v$ vanishing there. The symmetric lift
\[
v(X)\ell_C(Y)+\ell_C(X)v(Y)-v(0)\ell_C(X)\ell_C(Y)\tag{9}\label{eq:9}
\]
has these zero rows and this axis. Thus the observed rows of a random table are independent of its constant, since any constant shift is available and fibers have equal sizes.

\medskip\noindent\textbf{Lemma 5 (word hiding).} For $d=3f$ or $2f$ and an evaluation polynomial $F_0$ of degree at most $d$, use $d-f$ independent fresh aggregate mask axes $M_k$ per scalar and open
\[
P_0(X)=F_0(X)+\sum_{k=1}^{d-f}X^k M_k(X).\tag{10}\label{eq:10}
\]
Fix the operand tables, and fix the rows at $C$ of a remaining independent honest mask supplier, even fixing all other suppliers. The word is uniform subject exactly to its constant and its values at $C$.

\medskip\noindent\textbf{Proof.} For $f>0$, the possible additive changes are
$X\ell_C(X)\mathbb K[X]_{\le d-c-1}$.
In fact (9) permits any multiple of $\ell_C$ through degree $f$ per mask. After removing $X\ell_C$, the intervals of powers $[k-1,k-1+f-c]$ cover 0 through $d-c-1$. Every change vanishes at zero and the specified points. Equal kernel sizes give uniformity. If $f=0$, there is just the constant.\hfill$\square$

For correction from $n_0\ge d+2f+1$ evaluations $v_i$ with at most $f$ errors, solve $Q_0(\alpha_i)=v_iE_1(\alpha_i)$, $\deg Q_0\le d+f$, $E_1$ monic of degree $f$. Include each error factor in $E_1$ and pad to give existence. For any solution $Q_0-P_0E_1$ has at least $n_0-f>d+f$ roots, hence vanishes. Divide and verify. Deterministic linear elimination is applied coordinatewise, with absent entries treated as zeros. In the promised case all coordinates decode correctly.

\subsection{Protocol at \texorpdfstring{$N\ge5f+1$}{N >= 5f+1}}\label{sec:5.2}

\textbf{First send.} Each supplier sends each position its rows of the tables for joint tape variables, all free encoding variables and all word masks, and of its own output-pad tables. Independently per supplier, table and unordered pair of different recipients, the lower-index recipient sends the other a fresh field pad. This is a comparison pad used once. Invalid comparison pads default to zero. Keep the validity flag of each original row bundle.

\textbf{Second send.} Per supplier each recipient posts its flag and for each other recipient $j$ the row evaluated at $\alpha_j$ plus the comparison pad, for every table. Privately send the unmasked evaluations to $j$ in the same activation. Use fixed dummy values for invalid rows. Include the analogous local copy. Discard publicly invalid or absent vertices or vertices declaring invalid rows. Mark a bad edge when posted masked crossings differ for any table. Repeatedly remove both endpoints of the lexicographically first remaining bad edge. Qualify a supplier precisely when its retained set has size at least $N-2f$. A rejected supplier contributes zero, including to its own private pads.

For a qualified supplier, at every position $j$ correct the private copies at retained nodes as a degree-$f$ row, even when $j$ was removed. Save original and recovered data separately. This is the qualification cutoff.

\textbf{Remaining $s_0$ sends.} Sum qualified axes for each joint variable. An output pad uses only its qualified owner's axis. For every entry of (8) evaluate at the sender's node using the current public inputs, then apply (10) with $d=3f$. Post all evaluations of this stage together. Correct on all $N$ nodes, take constants, decode (8) and do the public processing. Owners unmask private outputs. Each honest owner knows its own pad constants.

\medskip\noindent\textbf{Lemma 6 (delivery).} Every honest position obtains the same public output and its prescribed private output for the implied tape, with no rejection.

\medskip\noindent\textbf{Proof.} For a supplier honest at its first send, all positions honest through cutoff have valid original rows and their mutual comparisons match. Each single or paired deletion consumes a new position outside this honest set, so loses at most $2f$ vertices in total. For every qualified supplier there are at least $N-3f\ge f+1$ retained honest rows. Their crossings agree by equal pads and they determine a single table. If honestly supplied this is the original one. The honest copies to any $j$ are its row evaluations by symmetry. There are at least $N-2f\ge3f+1$ retained slots and at most $f$ errors. Thus every honest computation uses the same corrected tables, including contributions of qualified faulty suppliers. Later exposures cannot alter the cutoff. The stage correction needs $3f+2f+1\le N$. Induct over stages using Lemma 4. An owner still honest has always qualified.\hfill$\square$

\subsection{Variant at \texorpdfstring{$N\ge4f+1$}{N >= 4f+1}}\label{sec:5.3}

The first two sends, including private copies, are retained. After invalid vertices are removed, a public crossing opening is requested for each mismatching pair instead of deleting pairs. In \textbf{send 3}, both endpoints and the supplier post unmasked crossing vectors in independent slots, even when two roles coincide. Endpoints use original rows. The supplier uses its actual tables. A missing or malformed required supplier answer disqualifies it. Simultaneously remove endpoints with any required answer absent, malformed or different from the supplier's answer. Require at least $N-f$ retained vertices for qualification. Use the same private copies as before and take this new cutoff.

A supplier honest through cutoff keeps all honest endpoints. A supplier exposed after its first send may now fail qualification. For any qualified supplier all retained honest crossings agree, either by the common pad or by both openings matching. At least $N-2f\ge f+1$ honest rows determine the table. The retained $N-f\ge3f+1$ copies suffice for correction. Any qualified supplier honest at first send contributes its original table.

Expand the entries of (8) into monomials. For each private cubic occurrence $abc'$ in any stage reserve an independent joint variable $R$. In \textbf{send 4} open $\theta=ab+R$ at zero by a separate masked word. Later substitute $(\theta+R)c'$ for that occurrence. At zero this equals $abc'$ in characteristic two. The identity elsewhere is unnecessary. Public input placeholders in the affine middle matrix are fixed wires. A term involving one has private degree at most two, so all private cubic factors are known before any stage. Reserve the extra variables and masks in the first send. Every selector and every stage word now uses $d=2f$ in (10), requiring $N\ge4f+1$. Conditional on all other joint inputs the selectors are independent uniform at zero. Stage constants still have exactly the law of (8). This uses $4+s_0$ sends.

\section{Exact simulation and the three private stages}\label{sec:6}

\subsection{\texorpdfstring{F\kern.05em u}{Fu}ll adaptive histories}\label{sec:6.1}

\medskip\noindent\textbf{Theorem 7.} In either roster range the dealer tape is uniform, including under rushing and adaptive exposure. The joint law with the audit, outputs and all authorized histories has a polynomial-time straight-line simulator using only the public fields and registered private outputs. The extra distinguishing advantage is zero.

\medskip\noindent\textbf{Proof.} Use elimination with uniform free coordinates over $\mathbb K$ for each affine sample. A finite field element uses exactly $\beta$ fair bits. The simulator retains a partial record for each hidden role and never resamples a revealed field. A supplier controlled at its first activation is handled by storing literal input packets, including inconsistent or invalid ones.

\emph{Before qualification.} For a still hidden honest supplier, on first need of a recipient's row draw a uniform table completion of the already disclosed rows and keep only the new row. This is independent of the constant even conditional on the previous rows by (9), since at most $f$ points are needed. If the supplier itself becomes exposed, draw the full conditional table. Actual sent rows remain in force even if that supplier now deviates.

An honest private crossing sent to an exposed endpoint for an honestly supplied table is fixed by that endpoint's own original row. For two hidden endpoints the two honest public comparisons use one common uniform masked value. Sample it when the first is needed. On first exposure of an endpoint the original crossing and this value determine the comparison pad uniquely. If a pad has already been disclosed use the actual pad. If the pad sender deviated, the simulator has the actual packet or its default. On inputs supplied under control the honest endpoints' rows are known, so use ordinary pads and both actual evaluations. If a supplier is exposed after some comparisons, retain the prescribed values and condition the pads accordingly. An unobserved pad has exactly one completion for each prescribed masked crossing and underlying value. Each pad occurs in only this comparison. These rules work also when exposure intervenes between the two posts. No state is returned for an activation that has yet to occur.

In the smaller-roster procedure, on a table supplied honestly a disputed comparison has at least one already exposed endpoint. Hence its original crossing is available from a disclosed row. Honest answers are computed from that row even if an endpoint lied. For initially controlled suppliers all original rows at honest endpoints are available. Thus this extra public batch adds no constraint on the hidden constants. Invalid raw messages, intermediate calculations and original and corrected rows are all distinct records.

Consequently at cutoff, conditional on the controller's observed transcript, the remaining honestly supplied tables are uniform subject to the disclosed rows, with the comparison pads completed as described. More precisely one can condition also on all exposed suppliers' actual tables and the literal controlled sends. The flags and decisions use no additional information about hidden tables. This follows successively since the only other observed values on honest interior edges are independent pads translated by crossings. For a controlled qualified supplier interpolate the canonical table from retained honest rows, already known to the simulator. At an exposed node keep the canonical evaluation for analysis separately from its actual state. A corrupt process need never have computed anything correctly.

\emph{From cutoff through release.} Every still hidden supplier qualifies. For each joint input, the sum of their independent uniform constants plus the known offset is uniform. This holds jointly over the disjoint tables. Thus taking basis bits gives an independent fair dealer tape. Given any fixed totals, every proper subset of the hidden contributions has its original uniform law, because the last summand is fixed uniquely after the others. This remains true conditional on any function of the totals, in particular the audit and all matrices released from them. A supplier will always remain hidden after any allowed exposure. For $f=0$ no exposure has to be answered.

For already exposed owners, form ciphertexts from their private dealer outputs and the actual qualified pad bits or zero. For hidden owners draw independent uniform ciphertexts. At a later exposure the prescribed ciphertext and ideal private output fix the basis bit of the owner's pad constant. The other coordinates are uniform. This reverses the order of drawing an independent pad. Store these ciphertexts privately from cutoff. For the smaller roster sample the selectors uniformly. Every fixed set of aggregate operands and selectors prescribes the corresponding aggregate $R$'s, which does not affect the proper-subset argument.

Use Lemma 4 to generate (8) for each output bit at its stage. The matrix coins for different bits are independent. The sampler does not need to invert the dealer. Before the first honest post for a word, compute its correct evaluations at the exposed nodes from the canonical rows and current public operands. Choose and keep a uniform degree-at-most-$d$ word with those values and the required constant. To justify this, first fix all computational tables, including encoding variables, conditional on compatible constants. The remaining masks of one hidden supplier span the space in Lemma 5. Every compatible polynomial has the same number of mask completions regardless of the operands. Distinct words use disjoint masks. Thus, given its constant and exposed evaluations, fixing the entire word has no further effect on the relative weights of these computational tables. Earlier public results only set public arguments. Keep the word unchanged across interruptions in the batch.

\emph{Extending exposure.} Let $C$ be the current exposed set, $j$ newly exposed and $C'=C\cup\{j\}$ of size at most $f$.

\begin{enumerate}
\item For all hidden computational tables sample their rows at $j$ by conditional linear completion, including those supplied by $j$. The extended rows remain independent of each constant by (9). Sample $j$'s own joint contributions by the proper-subset rule, and its output pad constants by the ciphertext rule. Complete its own computational tables uniformly conditional on these constants and rows. For known suppliers use the stored original and canonical rows. This fixes the operands of each existing word at $j$.
\item For each existing word solve for the formerly hidden mask tables subject to their old rows and just the additional equation (10) at $j$, subtracting known contributions. Take a uniform solution and retain all new rows and the complete tables supplied by $j$. Discard the other provisional entries. For a future word perform this step without the equation.
\item Rebuild original packets, private copies, comparison pads, public posts and deterministic local computations in dependency order through the exposure cut. The row at $j$ fixes every honest crossing with it. Previously sent word evaluations agree by the added equation. Raw corrupt inputs remain as delivered.
\end{enumerate}

For step 2 the new equation is onto under the old constraints by Lemma 5 since $j\notin C$. For any projection retained by this step and any compatible full computational tables, subtract a provisional mask completion from the required polynomial. The residual vanishes at zero and all of $C'$. A remaining hidden supplier can realize every such residual by Lemma 5. Hence the fraction satisfying the whole polynomial after fixing the projection is exactly
\[
|\mathbb K|^{-(d-|C'|)} .
\]
It is independent of that projection and the computational completion. This proves the distribution of the discarded variables can be deferred and that the new computational rows were unweighted. The argument multiplies across the independent mask families. It also works after the final release. Induction gives the claimed classical law, and \S\,13 gives its interactive quantum interpretation.\hfill$\square$

\subsection{Implementing the signed genesis exactly}\label{sec:6.2}

\medskip\noindent\textbf{Lemma 8.} The sampler in \S\,3.1 with the local algorithm of \S\,8 has three stages of the type in \S\,5.

\medskip\noindent\textbf{Proof.} Reserve all coins in advance, including all $256g$ starts per part.

\begin{enumerate}
\item Release the verification key, structure, masked deliveries, label coin $\rho$ and tag $\tau$. Locally form the genesis record, digest, label and all predicate roots $D$ of \S\,8.
\item For each predicate release its $C$ of (16) and all trial pairs $(l_j,K_j)$ of (17), projecting the starts from the tape. Compute the public challenges for every start and the zero start locally.
\item Recompute the private quantities from the same tape. Form the responses, test the boxes and the clipped dyadic coin, and select the first success or the prescribed fallback. Release the signature. For the coin let $A_1,D_1$ be the products of the binomial coefficients of the output and input arrays respectively in (18). Outside support use zero. With $0\le r_1<2^{64g}$ uniform, test 
\[
2D_1(r_1+1)\le 2^{64g}A_1 .
\]
 The denominator is positive on sampled starts. Counting integer $r_1$'s gives exactly the clipped floor. No individual seed or nonce is released as an extra field.
\end{enumerate}

Here are circuit details. A constant number of $O(\log n)$-bit integers can be processed by polynomial truth tables with balanced AND and OR. Powers of public nodes and numerical binomial coefficients can be precomputed. A sum of polynomially many polynomial-length words reduces triples to pairs by coordinatewise XOR and shifted majority, with enough guard bits. The number of words shrinks geometrically to two. A final carry is an OR over generating positions with propagation to that place, each implemented by balanced trees. This gives logarithmic depth for the sum, comparisons, subtraction and the product of two words by shifted partial products. For a small modulus use a sum of precomputed bit weights followed by a polynomial-range reduction. Use signed offsets as needed. Capped selection tests all prior failure bits in parallel. Thus Shamir evaluation, bit counts, matrix products, norms and first-success selection use a constant number of logarithmic-depth layers.

For completeness, let $b_0\ge1$ bound the bit length of any long product in the coin test, polynomial since its factor count and factor bit sizes are polynomial. There are at least $b_0+1$ primes through $2m_0$ for $m_0=16(b_0+1)^2$. As in \S\,2.3,
\[
(2m_0)^{\pi(2m_0)}\ge\binom{2m_0}{m_0}\ge4^{m_0}/(2m_0+1).
\]
Use $\log_2(2m_0)\le5+2b_0$ and $2m_0>(b_0+1)(5+2b_0)+1$. Enumerate by trial division. For each such prime tabulate nonzero residues as powers of a generator. Indeed the least common multiple of the orders in a finite multiplicative subgroup of a field is attained by taking the product of elements of the maximal prime-power orders, obtained by powering. The orders are coprime, so the product has their product order. The polynomial root bound for that exponent forces it to equal the group size. Search in each small group.

For each prime a zero flag and a sum of indices modulo its group order give the product residue $r_i$. For the product $P_1$ of the chosen primes the sum
$\sum_i r_i(P_1/p_i)((P_1/p_i)^{-1}\bmod p_i)$
has these residues and is below $P_1\sum_i p_i$. Test all polynomially many possible multiples to subtract in parallel and choose the remainder in $[0,P_1)$. Two such remainders would differ by a multiple of every prime, hence by a multiple of $P_1$. Since $P_1>2^{b_0}$, the remainder is the integer product. All tables are deterministic polynomial-time compilation. This proves the depth claim without bounding the depth of a public digest or challenge evaluation.\hfill$\square$

Thus the costs are $2+3=5$ and $4+3=7$. Both sides use the identical finite sampler. The field cap introduces no error into this comparison.

\section{One private stage for any polynomial-clock dealer}\label{sec:7}

\medskip\noindent\textbf{Theorem 9.} For an arbitrary fixed polynomial-clock dealer the costs are three sends at $N\ge5f+1$ and five at $N\ge4f+1$. For every efficient continuation test $B_0$ the signed real-minus-simulated probability difference is
\[
J_*g(D_\mathrm{gen}).\tag{11}\label{eq:11}
\]
The decision input uses at most
\[
m_\mathrm{gen}=\max\left(1,(1+g)\max_i\sum_{G_0:\ i\text{ input to }G_0}
                                                2^{\operatorname{arity}(G_0)}\right)
\]
rows. Here $J_*=d_2(J_\mathrm{wires})$ for the number of wires including inputs, padded to at least one. Delivery and unbiased output are unconditional.

\medskip\noindent\textbf{Proof.} Unroll the bounded computation into a polynomial-size acyclic circuit of unary and binary gates. For example maintain polynomially many tape cells, head location and machine state, update by Boolean multiplexers for each step and retain a halt flag. Merge repeated inputs of one gate into a unary truth table. Constants are fixed input wires. Include the owner pads as inputs, with the final XORs inside the circuit. Output just the required public fields and ciphertexts. The private judge keeps the underlying dealer data separately.

Independently for each wire $i$ draw two uniform $s_{i,0},s_{i,1}\in\mathbb Z_q^n$ and a fair $\pi_i$. Its label for value $v$ is $(\pi_i\oplus v,s_{i,v})$ in $1+g$ bits. Release active input labels and the permutation bits of output wires. For a gate on ordered distinct inputs $i_1,\ldots,i_d$ with output $j$, prepare all logical rows $v\in\{0,1\}^d$ at physical addresses $(\pi_{i_l}\oplus v_l)_l$, omitting logical names. For each bit $y$ of the output label at the truth-table value, include independent uniform $\alpha_l\in\mathbb Z_q^n$ and
\[
c=\sum_l \alpha_l^Ts_{i_l,v_l}+e+(q/2)y\bmod q.\tag{12}\label{eq:12}
\]
Use fresh columns and a fresh decision-law error per bit per row. Subtracting the known terms at the active address and reading one on $[q/4,3q/4)$ recovers $y$ because $E_0<q/4$. This proves decoding by gate induction for the entire support. Generating these tables requires only local truth tables, multiplexers, bit counts, modular sums and products, all of logarithmic depth by \S\,6.2. Internal active wire values need not be computed in this stage. Encode all the released bits by \S\,5, using joint field variables for all independent garbling coins. Apply the owner pads just once.

For comparison first use the full-history procedure of \S\,6 on the real encoding string. The driver knows the dealer tape here. At cutoff use actual exposed pad bits or zero and fresh independent pad bits for still hidden owners. On later disclosure complete that owner's pad tables subject to its chosen bits. This use of Theorem 7 is valid conditional even on the aggregate garbling coins, since every disclosed proper subset of contributions to a fixed sum is uniform. It leaves the real underlying dealer state and audit untouched.

In topological order including input wires, assign every nonactive logical row to the earliest wire on which it uses an inactive input label. Replace the responses of all rows assigned to that wire by independent uniform residues, leaving columns uniform. Pad the sequence by empty replacements to $J_*$. For one step $i$ use the decision secret formally as the inactive vector at $i$. All the following data are computable without that vector.

\begin{itemize}
\item A producing gate mentions it in a plaintext only on nonactive rows, replaced at earlier inputs. Input release reveals only the active vector. Output decoding uses a permutation bit.
\item A consumer using this inactive label is either already replaced or belongs to this step. In the latter case use one supplied column and response per bit, adding the other known term, if any, and the output translate. The output wire is later and its vectors are known. The inputs are distinct.
\item The transcript procedure never needs the total of the relevant secret-sharing variables. Only a proper subset of their contributions is revealed. Count the consumer rows to obtain $m_\mathrm{gen}$.
\end{itemize}

The genuine law gives exactly the preceding game and uniform responses give the next. In particular the one error required by (12) is already in a genuine response. Intermediate strings need not be feasible encodings of some tape. The local transcript rules remain defined. Matrices (8) can be sampled for arbitrary bits, a word constant and at most $f$ prescribed evaluations can be interpolated, and the additional exposure equation is solvable by Lemma 5. No intermediate driver performs a global feasibility test. Honest decoding follows the unchanged active rows.

At the endpoint choose all active address bits and vectors independently uniformly. At each gate fill the one active physical row by (12) for its output active label, and the remaining rows by independent uniform columns and responses. Choose each output permutation bit to decode to the prescribed output. This gives the endpoint law because conditional on the logical computation, the active address bits were independent uniform, as were the active vectors. Repeated consumers use the same active label. The endpoint needs only the released public fields and ciphertexts, so the reversed owner-pad simulation of \S\,6 applies.

Choose one step by $\log_2 J_*$ independent fair bits, run the designated continuation once and output its test bit. Empty steps have zero gap. The signed gaps telescope to (11), without advice about their signs. Even before comparison, the qualified hidden sums are unbiased and every active row decodes exactly. Thus only the view comparison incurs the loss.\hfill$\square$

\medskip\noindent\textbf{Guide to the signing proof.}
For a true predicate, Lemma~11 gives the distribution of the root matrix $D$.
The term $P\epsilon(D)$ in \eqref{eq:21} pays for replacing the $P$ columns in one
projected trial comparison. Summing over the full list in \eqref{eq:25} before any
adaptive selection bounds the cost in the private estimate \eqref{eq:28}.
Equation~\eqref{eq:32} collects this estimate with the other errors.
Here $Q$ bounds operations, $D_*$ counts list addresses, and $g$ is the size parameter.
In $g(D_{\mathrm{ref}})$ and $g(D_{\mathrm{gen}})$ the argument is a decision algorithm
and $g(\cdot)$ denotes its signed gap.

\section{The local signature, specified completely}\label{sec:8}

The auxiliary secrets used in comparisons are sampled by the reductions and are absent from the real key.

\subsection{Labels and a finite simultaneous system}\label{sec:8.1}

A uniform $\rho\in\mathcal I_{B_J}^{9h}$ labels
\[
\lambda_R=J\rho+F\mathcal H(R).
\]
If distinct records share a label, equal digests give the trace of \S\,3.1. Otherwise $(\rho-\rho',\mathcal H(R)-\mathcal H(R'))$ is a nonzero relation on $[J\mid F]$.

The following Boolean computation takes $W$, a label $\lambda'$, $2\le d\le d_*$ in $\ell(d_*+1)$ bits, $C_*\in\mathbb Z_q^a$ and a packet. The packet has $d_*$ address bits and $d_*$ slots of $4h$ integers in $[-d_*-2,d_*+2]$, coded in $\ell(2d_*+5)$ bits each. Use the first $d$ address bits and slots, check codes there and require unused bits zero. For address $x'$ define $p_x=1+\sum_b x'_b$, and
\[
S_0=\{1,\ldots,d\},\quad S_d=\varnothing,\quad
 S_j=\{1,\ldots,d-j-1\}\cup\{d-j+1\}\ (0<j<d),\quad
 T_j=S_{j-1}\setminus S_j.
\]
Restrictions use increasing indices, low bit first. For $j<d$ let $L_j(x')u_j$ apply $G_a$ to block $x'|T_j$ of the four $h$-entry blocks of slot $u_j$, numbered from zero. The formulas give $|T_j|\le2$. At $j=d$, $T_d=S_{d-1}$ has one index. With $b=x'|T_d$ and blocks ordered $(b,c)$, $c$ fastest, let $L_d(x')u_d=G_a(u_{d,b,0}+p_xu_{d,b,1})$. Check
\[
L_1(x')u_1=\lambda',\qquad L_j(x')u_j=Wu_{j-1}\quad(2\le j\le d),
 \qquad Wu_d=C_*.\tag{13}\label{eq:13}
\]

\medskip\noindent\textbf{Lemma 10.} For any list of $2^d$ labels there are packets satisfying (13) at all their respective addresses with one common $C_*$, constructible in $2^d\operatorname{poly}(n)$ time. Two different labels at the same $d,C_*$ and address give a nonzero relation of coordinate size at most $2(d_*+2)$ on $W$.

\medskip\noindent\textbf{Proof.} Start with $f_0(x')=\lambda_{x'}$. At step $j<d$ produce
$f_j(x')=F_{j,r,0}+p_x F_{j,r,1}$ for $r=x'|S_j$. Together $r,\alpha=x'|T_j$ specify all indices in $S_{j-1}$. At the first step set $E_{r,\alpha,0}=(1-p_x)\lambda_{x'}$, $E_{r,\alpha,1}=\lambda_{x'}$. Later use the two $F$'s of the specified previous row. Set unused blocks to zero. For $c=0,1$ take the residue suffix sums and integer differences
\[
D_{r,\alpha,c}=\sum_{s'\ge r} E_{s',\alpha,c},\qquad
 b_{r,\alpha,c}=[D_{r,\alpha,c}]-[D_{r+1,\alpha,c}]
\]
in numerical row order with empty suffix zero. In each of the four blocks put $b_{r,\alpha,0}+p_x b_{r,\alpha,1}$. Coordinates have magnitude at most $1+p_x\le d+2$. On the selected block the gadget gives $f_{j-1}(x')$ by subtraction. Applying $W$ to the concatenated differences separately for $c=0,1$ gives the new $F$'s and $Wu_j=f_j$. The final slot is the same for every address, with four blocks $[F_{d-1,b,c}]$. Its image under $W$ is $C_*$. This proves existence even at $d=2$. For the second claim take the last differing slot. The next equation or the final one gives zero image under $W$, with the advertised bound by subtraction.\hfill$\square$

\subsection{Local predicates and evaluation matrices}\label{sec:8.2}

Fix a uniform fan-in-two Boolean circuit for the syntax and (13). Branch on each possible dimension, gate by equality to that dimension and OR the results. In each branch check padding and integer codes, count address bits, select blocks by bit multiplexers, and compute products and row sums modulo $q$ by signed conversion after checking ranges, ripple carries, complement and one for subtraction and low-word shift-and-add products. Use increasing-index scans and AND, OR, XOR, NOT. Any one fixed such compilation satisfying the bounds below is used throughout. Tag positions are the packet bits followed by all gate outputs. The $J_c$ local predicates are gate consistency per gate and output one. Each reads at most three tagged or external bits from the packet computation. Holding simultaneously is equivalent by gate induction to a correct accepting computation. Denote the number of tagged bits by $b_\tau$.

One may take $b_\tau,J_c\le g^{12}$. In detail there are fewer than $g^4$ packet bits, at most $d_*$ branches, and per branch fewer than $100(d_*+1)(a+1)(4h+1)$ word products, selections and additions for the matrix checks. This counts each term and its accumulator, block selection and final comparisons, even scanning all four blocks at every index. A word operation takes at most $1000(w+1)^2$ gates by the $w$ partial products and ripple additions with bounded gates per bit. A further $1000g^4(w+1)^2$ gates per branch suffice for per-bit code checks, padding, counting and controls. Substituting $a\le g,\ h=4g,\ d_*,w\le g,\ g\ge3072$ gives the stated bound.

A real tag is uniform
$\tau=(A_\tau,b_\tau')\in\mathbb Z_q^{b_\tau\times n}\times\mathbb Z_q^{b_\tau}$.
A hypothetical hidden bit string $\xi$ of length $i_*=g+\ell(d_*+1)+h$ encodes $(\theta,d,C_*)$ with $\theta\in\mathbb Z_q^n$. A tagged bit reads as one when the corresponding residue of $b_\tau'-A_\tau\theta$ lies in $[q/4,3q/4)$. With $W,\lambda_R,\tau$ fixed, form a separate branching program for each predicate. Read a hidden external bit directly or scan the $g$ bits of $\theta$ accumulating one residue for each needed tagged bit. A dummy read with identical children ensures at least one read. The bound is $T=4g$ reads. A program has binary hidden reads and terminals. To obtain the graph unroll by time, configuration and read count, merging equal triples and skipping deterministic work up to a read. Constantly many residues, indices, bits and counters use logarithmic space. With polynomial time this gives polynomial size. Read depth is one plus the number of preceding reads. Graphs are fixed before the evaluation tables are used.

The real key's remaining uniform independent matrices, all of height $n+1$, are
\[
\begin{gathered}
 B_i\ (i\le i_*,\, M\text{ columns}),\qquad
 P_r,Q_{ri}\ (r\le T,\ i\le i_*,\, k\text{ columns}),\\
 T_*\ (k\text{ columns}),\qquad
 E_l\ (l\le g,\, M\text{ columns}).
\end{gathered}
\]
There is one $P_r$ per depth. Following GSW-style homomorphic branching-program evaluation~\cite{GSW13,BV14}, set terminals $0,T_*$ for output zero, one, and in reverse order at bit $i$, depth $r$, with child matrices $U_0,U_1$, compute
\[
U_0+B_i[U_1-U_0+P_r]-Q_{ri}.\tag{14}\label{eq:14}
\]
The root is $D$. Reuse tables across all predicates and tags.

For analysis consider the following other distribution with $s_A,s_E$ independent uniform decision secrets. The bases $B_i^0,Q_{ri}^0$ are jointly genuine under $s_A$, and $E_l^0$ jointly genuine under $s_E$. The offsets $P_r,T_*$ are still independent uniform. Set
\[
B_i=B_i^0+\xi_iG,\qquad Q_{ri}=Q_{ri}^0+\xi_iP_r,\qquad
 E_l=E_l^0+[s_A]_lG .\tag{15}\label{eq:15}
\]
Here $[s_A]_l$ means the $l$-th digit bit. This changes (14) to the selected child plus $B_i^0[U_1-U_0+P_r]-Q_{ri}^0$.

\medskip\noindent\textbf{Lemma 11 (two root properties).} In (15), except on an event of probability at most $\gamma=i_*2^M e^{-64M}$, every false-predicate root on arbitrary inputs has column residuals of circular magnitude at most $C_0$ under $\nu_{s_A}$. For a true predicate with graph, hidden input and bases fixed independently of $P_r,T_*$, the root is marginally uniform. With real uniform tables a fixed independent graph always has a marginally uniform root.

\medskip\noindent\textbf{Proof.} The moment generating function of one decision error is $\cosh(z/2)^{2n^2}\le\exp(n^2z^2/4)$, since $(2j)!\ge2^j j!$ termwise. A signed sum of $m$ such errors exceeds $u_0$ with probability at most $\exp(-u_0^2/(mn^2))$, by Markov applied to the exponential at $2u_0/(mn^2)$. Maximize over $2^M$ signs at threshold $8nM$, then sum over $i_*$ bases. The residual row of each $B_i^0$ then has integer 1-norm at most $8nM$. Each $Q_{ri}^0$ error is at most $E_0$. Add the selected path's contributions from the zero terminal. This proves the simultaneous bound.

For a fixed true path, condition on $T_*$ and process deeper depths first. At each visited depth all child differences are fixed by the deeper offsets and the conditioned data. The new independent $P_r$ makes the digit argument uniform independently of those data. There is one selected node per visited depth. The resulting digit matrices along the path are jointly independent of $T_*$. The root is $T_*$ plus a sum independent of it. The real graph instead subtracts the uniform $Q_{ri}$ at the first read, unused by any deeper node. Neither statement needs joint uniformity across predicates.\hfill$\square$

\subsection{Public challenge and actual signing}\label{sec:8.3}

Let $H^\#=[H\mid2H\mid\cdots\mid2^{u-1}H]$. Encode a representative $y$ by magnitude digits carrying each coordinate's sign, in planes $y^\#\in\{-1,0,1\}^P$. Thus $H^\#y^\#=Hy=Y$. Write $\mathrm{fold}(z)=\sum_i2^i z^{(i)}$ across planes starting at zero.

Following the standard-model correlation-intractable Fiat--Shamir paradigm from plain LWE~\cite{PS19} via homomorphic branching-program evaluation~\cite{GSW13,BV14}, a challenge takes $M$ pairs $(l_j,K_j)$ with $l_j$ of height $a$, $K_j$ of shape $(n+1)\times P$. For pair $j$ a second, hypothetical scan takes $g$ hidden bits encoding $s_A$. For each column $K_{j,i}$ use the centered representative modulo $q/\Delta$ of
\[
\left\lfloor ((\nu_{s_A}K_{j,i}\bmod q)+\Delta/2)/\Delta\right\rfloor
\]
with unsigned residue in the numerator. Call the vector $\tilde r_j$. Output prediction $p_j=0$ precisely if $\tilde r_j\in\mathcal I_{B-1}^{P}$ and $H^\#\tilde r_j=l_j$. Scan ranges once, then recompute the coordinates for each row product. There are at most $(a+1)Pg\le T_o$ hidden reads, with logarithmic workspace. Form the graph as above. Publicly evaluate its terminals by zero and $G_{:,j}$, respectively. At a read of bit $l$ use $u_0+E_l[u_1-u_0]$ on child columns. With root $V_j$ define $\mathcal C((l_j,K_j)_j)=[v_*+\sum_j V_j]$.

Under (15) each read differs from the selected child by $E_l^0[u_1-u_0]$, with projection bounded by $ME_0$. Thus
\[
\left|\nu_{s_E}\left(\sum_j V_j-G(p_j)_j\right)\right|_q
           \le E_0M^2T_o<q/2 .
\]
If the challenge equaled the prediction vector, the parenthesis would equal $-v_*$, of projected magnitude $q/2$. Hence they differ in at least one bit.

The honest signature draws $\rho,\tau$ once and computes all predicate roots. Independently per predicate choose a binary uniform $k\times P$ seed $R_y$ and set
\[
C=D R_y+v_\Delta(y^\#)^T.\tag{16}\label{eq:16}
\]
Keep it for $256g$ independent trials. Let $w_s(t)=2^{-2s^2}\binom{2s^2}{s^2+t}$, zero outside support, extended by product to arrays. A draw counts $2s^2$ fair bits and subtracts $s^2$. In one trial, independently for $j=1,\ldots,M$, draw uniform $r_j\in\mathcal I_B^P$ and $S_j\in\mathbb Z^{k\times P}$ of law $w_s$. Form
\[
l_j=H^\#r_j,\qquad K_j=D S_j+v_\Delta r_j^T,\qquad
 c=\mathcal C((l_j,K_j)_j),\quad z_j=r_j+c_jy^\#,\quad b_j=S_j+c_jR_y.\tag{17}\label{eq:17}
\]
Require $z_j\in\mathcal I_{B-1}^P$ and every column of $b_j$ of 1-norm at most $4ks$. Using Lyubashevsky-style rejection sampling~\cite{Lyu12}, on passing these tests accept with probability
\[
\min\{1,w_s((b_j)_j)/(2w_s((S_j)_j))\}\tag{18}\label{eq:18}
\]
rounded down to a multiple of $2^{-64g}$. Take the first success. On exhaustion recompute with all $r_j,S_j$ zero and return directly. The fallback satisfies the bounds since $B>2$ and the seed is binary. The signature contains $\rho,\tau$ and each $(C,c,(z_j,b_j)_j)$ in predicate order. At genesis alone also publish (17)'s pairs for every raw trial. No retry timing is exposed.

Verify formats, intervals and column norms, recompute roots and check for every part
\[
c=\mathcal C\left((H^\#z_j-c_jY,\ D b_j+v_\Delta z_j^T-c_jC)_j\right).\tag{19}\label{eq:19}
\]
Substitution cancels both witness-dependent translates, including in the fallback. This proves correctness for every key and signer tape.

\medskip\noindent\textbf{Lemma 12 (verification dichotomy in the comparison).} Under (15) on the good event of Lemma 11, for every accepted tuple either the decoded packet satisfies (13), or the analysis keys give a deterministic representative $\widehat y$ with $H\widehat y=Y,\ \|\widehat y\|_\infty\le X$.

\medskip\noindent\textbf{Proof.} With all predicates true the gate checks prove the first case. Otherwise take the first failed predicate. At any $c_j=0$, the second argument of (19) has projected residual from $D b_j$ at most $4ksC_0<\Delta/2$ in each column. By $q/\Delta\ge4B$, the rounded centered vector is exactly $z_j$ and the first argument equals $H^\#z_j$. Hence $p_j=0$. At the first disagreement necessarily $c_j=1,p_j=0$. The definition of prediction then gives $H^\#(z_j-\tilde r_j)=Y$. Folding this difference gives $\widehat y$ with coordinate magnitude at most $2B(2^u-1)<X$. The calculation uses no honest form of $C$.\hfill$\square$

\section{A single statistical bound including the raw genesis trials}\label{sec:9}

Total variation is half the sum of absolute mass differences. Coupling the pointwise minimum first gives a coupling whose disagreement probability equals this distance. Applying the same probabilistic rule on either side cannot increase it. We will use finite conditional laws, sometimes inefficient, for probability bounds. No efficient decision procedure will sample an inefficient conditional law.

For a matrix $A$ of output length $b$ bits in whole residues and $d$ columns, write $\epsilon(A)$ for the distance from uniform of $A$ times a fresh uniform binary vector. For uniform $A$,
\[
\mathbb E\epsilon(A)\le \mathcal L(b,d)=2^{(b-d)/2}/2.\tag{20}\label{eq:20}
\]
Indeed distinct binary inputs differ by a unit in some coordinate, so their collision probability is $2^{-b}$. For the fixed-matrix mass function $p_A$, expand $\sum_y(p_A(y)-2^{-b})^2=\sum_y p_A(y)^2-2^{-b}$. Averaging two independent inputs gives at most $2^{-d}$. Apply Cauchy--Schwarz over entries and then matrices. Fixed translations preserve distance. Conditioning on higher bits gives the low-bit bound for power-of-two boxes.

\medskip\noindent\textbf{Lemma 13 (projected trials).} For fixed public inputs of one part, including $D,Y$, and any feasible $y^\#$, the public part together with all its projected starts can be replaced by a rule of those public inputs alone at variation cost at most
\[
P\epsilon(D)+2^{-16g}.\tag{21}\label{eq:21}
\]
The same bound holds for only the returned part. The rule extends to disclosure of all raw local signing history by a later conditional kernel given the actual witness.

\medskip\noindent\textbf{Proof.} First fix $C$ and a feasible pair $\omega=(y^\#,R_y)$ satisfying both image equations. At one trial let $\nu$ denote the law of the projection vector $P_\mathrm{raw}=((l_j,K_j))_j$. It is independent of $\omega$. A bounded solution $u'=(c,(z_j,b_j)_j)$ of (19) determines a unique projection $\Phi(u')$ from the arguments of that equation, and a unique antecedent
\[
r_j=z_j-c_jy^\#,\qquad S_j=b_j-c_jR_y .
\]
These lie in the sampling support since the smaller box allows a unit shift and $4ks+1<s^2$. Substitution recovers exactly $c$. The successful joint submeasure $a_\omega$ of the projection and solution is dominated pointwise by the common measure
\[
\mathbf{1}_{P_\mathrm{raw}=\Phi(u')}\,\tfrac12(2B)^{-MP}w_s((b_j)_j).\tag{22}\label{eq:22}
\]
Before rounding the mass is the minimum of this expression and the antecedent probability. We bound the missing mass and exhaustion separately.

Let $m_b=MkP$ and $d_c=(c_jR_y)_j$ flattened, with entries zero or one. For $|t|\le5ks<s^2/2$ the ratio of successive masses is $(s^2-t)/(s^2+t+1)$. Removing the extra one in the denominator changes its natural logarithm by at most $2/s^2$. Expanding $\log(1-z)-\log(1+z)$ for $|z|\le1/2$, the terms after $-2z$ have magnitude at most $2|z|^3/(1-|z|^2)\le4|z|^3$. Thus
\[
\left|\log\frac{w_s(t+1)}{w_s(t)}+\frac{2t}{s^2}\right|
                \le 2/s^2+4|t|^3/s^6 .
\]
Here $s/k\ge256M$ since $P\ge k$, and
\[
4m_b/s^2+500m_b k^3/s^3
 \le 4/(256^2 M)+500(k/M)^2/256^3<1/4 .
\]
For $\|S\|_\infty\le5ks$, if either $|\langle S,d_c\rangle|$ or $|\langle S+d_c,d_c\rangle|$ is at most $s^2/8$, their difference is at most $m_b$. Summing the log bound gives absolute log likelihood ratio below $1/2$, hence a ratio between $1/2$ and 2.

For $T'$ from the independent product mass $w_s$, the moment argument in Lemma 11 with $s$ in place of $n$ gives
\[
\Pr[|\langle T',d_c\rangle|>s^2/8]
 \le 2\exp(-s^2/(64m_b))\le 2e^{-1024M}.
\]
The zero displacement case has probability zero. To bound the deficit in (22), apply this inequality to the \textbf{output} $b$ for each fixed $c$. Sum freely over at most $(2B)^{MP}$ possible $z$'s, discarding the verification condition. For remaining solutions $S=b-d_c$ has entries bounded by $4ks+1$, and the ratio shows that clipping caused no deficit. Summing over $c$ and charging the dyadic floor averaged over actual antecedents bounds the total deficit by
\[
\zeta=2^{M+1}e^{-1024M}+2^{-64g}.
\]
This does not condition a product distribution on a challenge.

For success instead use the tail estimate on the \textbf{input} $S$ simultaneously for all $2^M$ choices. The probability that a column has 1-norm above $3ks$ anywhere is at most $MP2^k e^{-9k}$, by the signed sum bound with $k$ entries. Both exceptional probabilities are below $2^{-32g}$ since $k=32M,\ g\le M\le2g,\ P\le g^2,\ g\ge3072$. Having all $r_j$ in $\mathcal I_{B-2}^P$ fails with probability at most $2MP/B\le1/4$. Otherwise, outside the exceptions, the boxes pass and (18) is at least $1/4$ before rounding. Hence true success is at least $(3/4-2\cdot2^{-32g})(1/4-2^{-64g})>1/8$. Exhaustion costs at most $(7/8)^{256g}\le e^{-32g}$.

For two feasible pairs their success submeasures differ in 1-norm by at most $2\zeta$ by common domination. Their actual failure masses at each projection are $\nu(P_\mathrm{raw})-\sum_{u'}a_\omega(P_\mathrm{raw},u')$. These differ in 1-norm by at most $2\zeta$ as well. Consequently the one-trial distributions including the projection and either a success or a failure marker differ in variation by at most $2\zeta$. This argument subtracts only genuine submeasures from $\nu$.

Use as public rule the actual trial law of the first feasible pair in a fixed finite enumeration at this $C$, or a fixed default if none. Couple independent trials, keep every projection and the first success and use a default fallback in the rule. The total charge is bounded by $512g\zeta+2e^{-32g}\le2^{-16g}$. This proves the comparison at the original feasible $C$. Next replace $C$ by a uniform matrix at cost at most $P\epsilon(D)$ by (20) applied columnwise with the same public rule. This order needs no feasible witness at an arbitrary uniform $C$.

For a live signer condition its actual tape, including seed, thresholds, failed trials and reserved suffix, on the public result and actual witness and other fixed inputs. Use the same finite conditional law on both sides with a default on empty fibers. Delay until exposure, since future honest operations do not read past signing tapes, and cache the answer. Genesis has no readable dealer tape. For an approval keep every bank point fixed. Agreement of the classical preparation gives the same operation at every address simultaneously in (7).\hfill$\square$

\section{Ordered comparison of the reference game}\label{sec:10}

An \textbf{issued record} is the exact encoded record of an honest preparation, including unused and ineligible preparations. Log these classical records and inspect the verifying records of locked links and verified final objects including files. Record membership ignores the signature bytes. Use chronological then canonical order for every selection. The following comparison also works with the alternative final test of \S\,14.

\medskip\noindent\textbf{Lemma 14 (ordered comparison).} Write $\epsilon_\mathrm{ref}$ for the real reference probability. Put $\alpha=\mathcal L(h,8h)$, $\alpha_D=\mathcal L(M,k)$, $d=\max(2,\ell(Q))$, $D_*=2^d\le4Q$. Then $d\le d_*$ and
\[
\epsilon_\mathrm{ref}\le p_0+g_1+g_2+g_3+p_\mathrm{term}
                +h\alpha+Q(\alpha+2^{-16g})+QD_*2^{-h}.\tag{23}\label{eq:23}
\]
Here $p_0$ is a selected relation probability, each $g_i$ a signed decision gap, and $p_\mathrm{term}$ a filtered event in (15) defined below.

\medskip\noindent\textbf{Proof.} In the real game on a win with an inspected unissued record using an issued label, take the first pair. This has probability $p_0$. It yields the relation on $H$ or $[J\mid F]$ of \S\,8.1 while all these matrices are uniform. Remove this event by retaining the condition that no such pair occurs.

Using the gadget-trapdoor construction of Micciancio and Peikert~\cite{MP12}, change $J$ to $[J_0\mid G_a-J_0 K]$ with $J_0$ uniform of width $8h$ and $K$ independent binary of size $8h\times h$. Before using $K$ elsewhere this costs at most $h\alpha$ by (20). Write $K_J=(K^T\mid I_h)^T$, so $JK_J=G_a$. To sample $\rho$ for a given target $u'$, draw $r$ uniformly from $\mathcal I_{B_J+h}^{9h}$ and set
\[
\rho=r+K_J[u'-Jr].
\]
Accept in $\mathcal I_{B_J}^{9h}$. Each solution has exactly $q^a$ antecedents $r=\rho-K_J[d']$, one per residue vector $d'$ since their residuals equal $d'$, and the correction is at most $h$. Thus acceptance is uniform on the fiber. The interior $\mathcal I_{B_J-h}^{9h}$ suffices, so failure costs at most $18h^2/(B_J+h)<1/2$. Use $32g$ attempts and at most $32g$ trials per coordinate from $\mathcal I_{2B_J}$ for the larger box. Each coordinate trial succeeds with probability at least $1/2$. On exhaustion use $K_J[u']$, always in range and correct. Coupling costs at most $(1+32g\cdot9h)2^{-32g}\le2^{-16g}$.

In an honest signature the conditional $\rho$ given a label is uniform on its fiber. Given the suffix of $\rho$ and higher prefix bits, its label law is a translate using independent low bits of the first $8h$ positions. At fixed $J_0$ its uniform-distance bound $\epsilon(J_0)$ is independent of the record. Presample $D_*$ uniform labels and assign in preparation order, sampling the opening at $u'=\lambda'-F\mathcal H(R)$ by the preceding rule. Summing the fixed-matrix charges and then averaging costs $Q(\alpha+2^{-16g})$. The disclosed role coins are just the resulting $\rho$ bits. Up to this point unused suffix labels can be drawn after stopping. Exclude also an unissued inspected label in that suffix, at cost $QD_*2^{-h}$ by independence. Retain both exclusions henceforth, without assuming independence of any suffix later.

Fill (13) for this list at $W$ by Lemma 10. Let $\pi^+$ be the packet bits and consistent gate outputs at each address. These depend only on the list, $W$ and sizes. Make the following transitions, with $g_i$ equal to preceding minus following filtered probability. For each transition the supplied genuine law implements the following game and the uniform law implements the preceding one, so output the \textbf{complement} of the filtered event.

\begin{enumerate}
\item Keep evaluation tables uniform. Change raw tags to 
\[
b_\tau'=A_\tau\theta+e+(q/2)\pi^+\tag{24}\label{eq:24}
\]
 with one uniform $\theta$ and fresh errors, using $Q b_\tau$ rows. Add the known translate in either case. Uniform responses remain uniform. The driver does not need $\theta$.
\item Now generate these tags locally so $\xi=(\theta,d,C_*)$ in bits is known. Change $B_i,Q_{ri}$ as in (15) with $i_*(M+Tk)$ rows, independent uniform offsets $P_r,T_*$ and known translates. The outer matrices are still uniform. The driver needs no $s_A$.
\item Generate the preceding distribution locally with $s_A$ known and use $gM$ rows to change $E_l$ as in (15). The driver needs no $s_E$.
\end{enumerate}

The filters, actual win test, public projections, disclosures and reversible calls all run with the available data. Each comparison uses actual signing trials. The final filtered probability is $p_\mathrm{term}$, proving (23). At this endpoint the analysis secrets can all be drawn locally. Since $E_0<q/4$, (24) decodes its intended bits. Every issued predicate is true. Presample also the tags at unused indices for analysis. Each list graph and hidden input is fixed independently of $P_r,T_*$, so Lemma 11 and (20) give
\[
\mathbb E\sum_{\text{all list indices, predicates}} P\epsilon(D)
                           \le D_* J_cP\alpha_D .\tag{25}\label{eq:25}
\]
This nonnegative sum bounds any adaptively used subset without conditioning on its selection.\hfill$\square$

\section{Consistency and mobile disclosure at the terminal comparison}\label{sec:11}

\subsection{Selecting a relation or an estimate}\label{sec:11.1}

On a filtered win, allow the exceptional event of Lemma 11 at cost $\gamma$. All inspected unissued records have labels outside the entire list. For each such record with all predicates true, compare its decoded packet to the filled packet at the same address. Lemma 10 gives a nonzero relation on $W$. If this never happens, Lemma 12 gives a bounded representative for each unissued record. No representation argument on an issued signature is needed.

\medskip\noindent\textbf{Lemma 15 (induction over locks).} Either one can select a nonzero bounded relation on $H$, or one can assign a representative of norm at most $X$ to every authorized head, with the correct image and actual vector at every honest formation, whose reductions at each history lie on one polynomial of the right degree and constant $x$. Every supplied valid consistency opening and every submitted bounded opening at an honestly formed head must then agree with the assigned vector.

\medskip\noindent\textbf{Proof.} Start with the actual dealer openings. Traverse authorized extensions including a last lock followed by halt. For a row honest at posting use the actual representatives of its coefficients, cells and quotients. For a corrupt row use Lemma 12. Its records are unissued because the roles, attempt and row indices are bound, honest activations are atomic, the board has immutable slots and no oracle offers administrative signatures. For each cell test the integer vector
\[
a_i^O\widehat v_i+\sum_b m_{jb}\widehat v^w_{ib}
                      -\widehat v^d_{ij}-p\widehat z_{ij}.\tag{26}\label{eq:26}
\]
Its image is zero by (4). Select it if nonzero. Otherwise reduction modulo $p$ places each cell on its row polynomial with the correct weighted constant. For each honest head compare the actual opening used after repairs with the assigned cell. A difference has zero image by the checked private opening. Use actual head and sum representatives for honest posts, and Lemma 12 on the necessarily unissued records of corrupt posts. Test
\[
\sum_{i\in O}\widehat v^d_{ij}
                             -\widehat v'_j-p\widehat z'_j.\tag{27}\label{eq:27}
\]
Its image is zero by (5). If it vanishes as an integer vector the new head reductions are the column sums. Their polynomial has constant $x$ by interpolation. Store these representatives even on later exposure. Compare supplied openings by subtraction under their checked images. Absent a nonzero relation every stated conclusion follows. This only assigns a formal representative to a corrupt slot, with no inference of storage.\hfill$\square$

The coordinate bounds in (26) and (27) are $(t'p+1+p)X$ and $(t+1+p)X$, at most $Z$ since $t,t'\le n,\ p\le2n$. Each new representative is separately bounded, so no bound is iterated multiplicatively. Simple differences are bounded by $2X,2B_J,2(d_*+2)$ or one. Padding with zeros, Test 0 uses width $L+10h$ and terminal relations use width $L+4h$. All Euclidean norms are at most $U_\mathrm{rel}$.

After the preceding selections, use the first applicable candidate in this public priority order, with defaults on missing prerequisites. Its definition may use the independent analysis keys and logs, never the true master, private comparison outcomes, event bit or relation test.

\begin{enumerate}
\item Use the first binary master preimage claim with checked image, or the representative of a new structural genesis in a verified history. A changed structure has an unissued genesis record on $U$.
\item For an unauthorized history starting at the real genesis take the first diverging link. Its parent is authorized. The claimed old quorum contains a member outside the parent's ultimate exposure set since $|I_{\mathcal P}|<t$. Take the first such member. Its seal on that exact child is unissued since honest seals are made only after lock. A child locked before a halt is already authorized, which is essential here. Use the seal representative under that old head.
\item Use the first valid bounded representative claim on an unexposed head, or, in case of failed matching with an unissued demanded approval, its representative under that head.
\end{enumerate}

On the good paths compare the candidate with $x$ or the assigned head vector. Any difference selects a nonzero relation on $H$. Equality gives an estimate as in \S\,11.2. A correct bare guess can be counted separately. Remaining matching failures with all demanded approvals issued are covered in \S\,12, which can also select a digest relation. Let $p_4$ denote the probability of selecting one relation on a filtered terminal win, using the first applicable selection in this order. The selection runs with all genuine tapes in this comparison. It tests the exceptional error condition using the locally generated comparison secrets.

\subsection{Bounding exact estimates without postselection}\label{sec:11.2}

For the main candidate define an estimator that takes a binary master candidate as its guess and otherwise abstains on a nonbinary master candidate. At a selected head outside $I_{\mathcal P}$, reduce the claimed representative modulo $p$. Fill a set of $t-1$ other positions containing $I_{\mathcal P}$, in index order. For honest formations take actual evaluations. At a corrupt formation decode the actual locked head post by Lemma 12, with a fixed default if undefined. Interpolate the claimed value and the others to zero and guess only a binary result. For $t=1$ there is no completion set. Likewise define one estimator per returned entry for a syntactically correct unexposed bare claim, using the claim directly without checking its truth. A missing prerequisite causes abstention. These are separate estimators. Never give a single estimator all the completion sets.

\medskip\noindent\textbf{Lemma 16.} Each estimator has unconditional success mass at most
\[
\eta_x=D_*J_cP\alpha_D+QJ_c2^{-16g}
                  +Q\mathcal L(h,L)+Q2^{-16g}+2^{h-L}.\tag{28}\label{eq:28}
\]
On the no-selection paths an exact candidate or a correct bare claim makes the corresponding estimate correct.

\medskip\noindent\textbf{Proof.} The implication follows from Lemma 15. For the probability bound run the estimator on the unfiltered comparison, ignoring private monitors. Replace field draws by exact uniform ones, retaining the actual capped trial law conditional on each outcome. This costs at most $Q2^{-16g}$. Next use Lemma 13 on every honest signature part, retaining label openings, programmed tags and the projection list. The commitment $C$ in \eqref{eq:16} and the tag $\tau$ already occur in the final signature, so retaining them discloses no additional field. The first two terms of (28) follow from (25) and a sum over used parts. Retain conditional tape kernels for later exposures. At fixed setup each conditional bound is uniform in the witness. Sum these bounds before averaging over the initial setup.

Now replace each honest blinded image (3) by a fresh uniform word of $h$ bits. Given the actual field value and fixed $H$, the cost is at most $\epsilon(pH)$ since $H\bar y$ translates the distribution and the mask is fresh. Odd $p$ permutes residues, giving the third term by (20). Keep the conditional mask law uniform on the fiber given the image and field value, defaulting if empty. Recompute all subsequent quotient targets, contexts and public signature rules from the resulting public data. Quotient targets depend only on images. The conditional tape for a quotient needs the actual integers only when its signer is exposed.

For precision these replacements couple full processes until their first discrepancy. In the final process treat honest-to-honest private cells as accepted. Check actual corrupt-sender bytes and repairs. An honest sender repairs only for an already exposed receiver by reliable delivery and the honest complaint rule. Do not consult hidden fiber existence to decide a public branch. Use the public solution rule even for inconsistent public inputs and fixed defaults at any undefined operation. On common mass all honest checks, openings and tapes can be coupled identically. Sample conditional openings and tapes only on first need and reuse them. Public post checks use their actual bytes. These conventions define a process also away from common support.

It remains to show the resulting observed experiment and the one selected completion can be generated given $U$ and setup independent of the sharing. The following deferred choices are coordinatewise with separate records per lifetime, attempt, sender and receiver.

\begin{itemize}
\item For the initial polynomial request evaluations only on exposure and at the selected completion. There are at most $t-1$ distinct positions, so each new value is uniform independently of $x$.
\item In an honest row with still hidden sender, provide independent uniform field vectors at newly requested incoming positions. Such requests occur on delivery to a controlled role, later exposure, a repair to a controlled role or the one completion. Previously provided values are reused. There are at most $t'-1$ distinct requests for this row, even when the receiver later transfers again.
\item On exposure of an honest sender request its own parent value and conditional opening. For every row it posted honestly, including on failed attempts, complete its fresh positive coefficients uniformly subject to the weighted constant and requested cells. The affine fiber has equal size for every constant by \S\,2.3. Supply all field tapes, masks of coefficients and cells and signing histories with the now known witnesses, including integer quotients. Use this polynomial for subsequent cells. A sender corrupt at posting supplies literal traffic instead.
\item On disclosure of an honest receiver request all cells at its position and retain bad original bytes separately from repairs. Compute its own value from the cells used, then the conditional mask and signing tapes. For a receiver corrupt at formation use its measured post for estimator completion. The adversary controls its state. All accesses are charged to this incoming lifetime.
\item An unexposed retired sender's coefficients are never requested. Its cells can still be requested by charged incoming disclosures. A hidden receiver acting as an outgoing sender requires no incoming value merely to supply restricted evaluations of its fresh rows. A final completion requests actual values only at the honestly formed members of the chosen $t-1$ positions. This includes all earlier exposures and excludes the guessed point. A row of a previously exposed sender already has a fixed polynomial.
\end{itemize}

To prove the recursion, for any fixed parent value each specified list of $c<t'$ cells of a hidden honest row has probability $p^{-cL}$. Taking ratios gives the stated next-value law, and revealing the sender gives exactly the affine completion law. Fresh row coefficients are independent given their parents. Hidden sums affect no public image after replacement. Adversarial packets are checked using observed inputs. Conditional kernels access only values requested by these rules. Thus induction over the classical activations gives the exact resulting law. In particular, later outgoing rows never force an extra request for an earlier hidden parent just to answer an evaluation. This is why no factor counting possible mobile paths appears. Equal prepared classical data act identically on the caller's reference and registers, so the same induction holds under adaptive measurements.

Finally fix $H$ and independent setup. For each $U$, the subprobabilities of the estimator's different binary guesses sum to at most one. Sum over $x$ grouped by $Hx=U$ and divide by $2^L$. There are at most $2^h$ images, giving $2^{h-L}$. This proves (28). Bounding the main estimator and the at most $Q$ bare entries separately costs $(Q+1)\eta_x$.\hfill$\square$

\subsection{Privacy at the actual key}\label{sec:11.3}

For the reference experiment before the private test there is an information-theoretic interactive process using only $\mathsf{vk}$ and the independent caller state such that the joint state of $x,\mathsf{vk}$ and the caller's view differs from that process with the same $x,\mathsf{vk}$ by trace distance at most
\[
Q(\alpha+2^{-16g})+Q\mathcal L(h,L)
                       +QJ_c(P\alpha_D+2^{-16g}).\tag{29}\label{eq:29}
\]
Indeed keep the real $J$ and replace labels by uniform labels, drawing conditional $\rho$'s by enumeration, using the first $8h$ columns for the low-bit bound. Use the chosen label even on an empty-fiber default. This costs $Q\alpha$. Presample the $Q$ uniform labels and independent real tags. Each fixed graph has a uniform root by the real part of Lemma 11. Sum the marginal costs in Lemma 13 over this list as in (25). Apply the field and image changes and the recursion of Lemma 16 without completion or comparison keys. A classical coupling with disagreement mass $u$ gives trace distance at most $u$ for the resulting mixtures, since identical branches induce the same operations and normalized states have trace distance at most one. This proves (29). The privacy process here may be inefficient. The dealer simulator in Theorem 7 is efficient and receives the stipulated authorized outputs. These are different assertions.

\section{One coherent preparation has capacity one}\label{sec:12}

Consider a matching failure with all demanded approval records issued. Assign each demand to the first preparation of that exact approval record, breaking ties in canonical order. This fixes the history, position, width and bank, even when banks repeat or signature bytes differ. The assignment uses only the classical preparation log, eligibility information, exposures and verified outputs.

\medskip\noindent\textbf{Lemma 17 (a missing point).} At a given call fix a prefix before the fresh coins and a bank point of $b+4h$ bits. Project the input onto a subset of basis addresses whose answers use that point only through its $h$-bit image. Require the subset itself to depend on the point only through the image. For a parser using only the observable continuation and the image-based preparation data, the subnormalized probability of guessing that point on this projected input, with no exposure of its role, is at most $2^{-b-3h}$.

\medskip\noindent\textbf{Proof.} Condition on the other independent coins and the image. Within a fiber of size $r$ the point is uniform. The projected input and the post-call state on it are independent of the point within that fiber. Stop on disclosure of the role. No other disclosure reads its raw point and no later call reuses the preparation. The continuation up to that stop, including subsequent dependence on the caller's state, is the same map throughout the fiber. For projected mass $w'\le1$, the probabilities of the parser's different guesses sum to at most $w'$. Averaging gives at most $w'/r$. Weight by $r/2^{b+4h}$ and sum over at most $2^h$ fibers. The argument holds conditional on each permissible prefix.\hfill$\square$

For clarity about interference, a measurement or instrument with operators $K_{ij}$ satisfying $\sum K_{ij}^\dagger K_{ij}=I$ has the isometric representation $\psi\mapsto\sum_{ij}|i,j\rangle K_{ij}\psi$, with an inaccessible outcome copy and later operations controlled by the recorded outcome. Its observable law is the original law since distinct records are orthogonal. Purify initial mixtures by keeping their reference and apply this representation to all operations through a final success projection. For an analytical partition of input addresses into $r_0$ parts, let $u_j$ be the successful vector with the corresponding input projection inserted. By linearity and Cauchy--Schwarz,
\[
\left\|\sum_j u_j\right\|^2
                          \le r_0\sum_j\|u_j\|^2 .\tag{30}\label{eq:30}
\]
Use the same success projection before dropping any conditions inside individual summands. Only the analysis inserts these projections.

\medskip\noindent\textbf{Lemma 18 (matching).} Outside a selectable nonzero relation on $H$, the mass of these matching failures is at most
\[
\eta_\mathrm{bank}=\big(Q(Q+1)^2+2U_0^2\big)2^{-3h},
                 \qquad U_0=2Q(Q+h).\tag{31}\label{eq:31}
\]

\medskip\noindent\textbf{Proof.} If a demand was assigned to a call excluding its address, choose the first such demand. Compare its submitted openings with the points of the assigned preparation for the indices specified by its actual contribution. A different opening with the same digest gives the trace of \S\,3.1. Otherwise they are exact. For a fixed preparation and fixed target view of its pre-call width $b$, partition addresses as follows. Those not using this preparation, including rejections and wrong positions, miss the first required raw view point. For addresses using it, take the first raw bit differing from the target. Such a bit exists by exclusion. Each class misses the corresponding required point. No legal view is empty. The target raw bit determines which point is missing independently of the submitted signature. Apply (30) with at most $b+1$ parts, then bound each summand by just the one exact guess for its missing point and the no-disclosure condition. Lemma 17 gives $(b+1)^2 2^{-b-3h}$. Sum over at most $2^b$ targets after fixing that pre-call width and over at most $Q$ preparations. The cost is $Q(Q+1)^2 2^{-3h}$. No decision procedure loops through the targets.

If all assignments are eligible, failed matching forces two different demands assigned to a single call, since otherwise the assignment is an injection. Choose the first such pair. At different positions take their first required points. At the same position compare the two selectors $z$ of (6). A differing bit specifies two complementary points. If the selectors coincide then the views agree. Different signature bytes give a digest trace on the body, and equal signature bytes force a different submitted opening of a point with identical digest since the two canonical demands are distinct and their banks agree. This too gives a trace.

In either two-point case no basis address uses both. Any difference from a corresponding stored point gives a trace. For the exact case index potential points by preparation order, slot and side. At most $U_0$ exist. Fix a pair present at one call, with both preparations and widths fixed before the coins. Partition into addresses requesting the first point and all others. They respectively miss the second and the first. The partition may use the actual prepared signature, which reads only images. Stop on disclosure of either target. For the missing point fix the other fresh draws. The parser chooses guesses by the assignment and pair rule, with no guess on unrelated outputs. It requires no private equality comparison. Lemmas 17 and (30) give at most $4\cdot2^{-3h}$ per pair. Summing over fewer than $U_0^2/2$ unordered pairs proves (31). This reasoning permits repeated equal images or repeated banks. It never conditions on absence of a collision.\hfill$\square$

\section{Decision accounting and interactive composition}\label{sec:13}

\subsection{Paying for the comparisons}\label{sec:13.1}

\medskip\noindent\textbf{Lemma 19 (bounded-relation tests).} At each of the two selections with probabilities $p_0,p_4$ there is a one-input decision comparison with $g_j\ge(63/64)p_j$.

\medskip\noindent\textbf{Proof.} For the first test generate the top $n$ rows of $[H\mid J\mid F]$ using the uniform column parts of decision rows. For the second use $[H\mid W]$ instead. Fill remaining rows uniformly and run the respective game locally including all other matrices, analysis secrets when needed, the controller and the judge. In either case the selected matrix has the prescribed uniform law. Keep every supplied response $b$ hidden until selection, so the selection distribution is identical. On no selection return zero. For a selected nonzero relation $z$ test
\[
|b^Tz|_q\le8nU_\mathrm{rel}.
\]
The common secret term vanishes on genuine rows. Conditional on selection the error sum has mean zero and variance at most $n^2U_\mathrm{rel}^2/2$ because these withheld errors are independent of the selection. The second moment bounds failure by $1/128$. For uniform responses the sum is uniform on the subgroup of multiples of $d_0=\gcd(q,z_1,\ldots)$, by translation of equal fibers. Indeed the integer Euclidean algorithm expresses the gcd as a linear combination and every combination is divisible by it. Here $1\le d_0\le U_\mathrm{rel}$. Counting residues bounds passage by $(16nU_\mathrm{rel}+U_\mathrm{rel})/q\le1/128$ by (2). Subtracting yields the result.\hfill$\square$

Combining (23), Lemmas 15--18 and the exceptional event gives
\[
\begin{aligned}
 \epsilon_\mathrm{ref}&\le p_0+g_1+g_2+g_3+p_4+\eta,\\
 \eta&=h\alpha+Q(\alpha+2^{-16g})+QD_*2^{-h}+\gamma
                      +(Q+1)\eta_x+\eta_\mathrm{bank}\le\delta/64.
\end{aligned}\tag{32}\label{eq:32}
\]
To verify the numerical inequality use $\alpha=\mathcal L(h,L)\le2^{-14g},\ \alpha_D\le2^{-15g},\ i_*\le6g,\ D_*\le4Q,\ P\le g^2,\ J_c\le g^{12}$. Each exponential, including $2^M e^{-64M}$, is at most $2^{-4g}$ after removal of its multiplier. In (28) the sum of multipliers is bounded by $8Qg^{14}$. In (31) use $U_0\le10Q^2g$, so the multiplier is at most $204Q^4g^2$. The total in (32) is at most $2^{10}Q^4g^{20}2^{-4g}$. Now $\ell(g)\le g/128$ for $g\ge3072$, by checking through 4096 and doubling the endpoints. Hence $10+4d_*+20\ell(g)+6\le3g$ by Lemma 2.

Use one decision input of
\[
m_\mathrm{ref}=1+\max\{L+10h,L+4h,Qb_\tau,i_*(M+Tk),gM\}\tag{33}\label{eq:33}
\]
rows. Choose six fair bits before the execution. Assign respectively $12,11,11,11,12$ of the 64 outcomes to tests $0,1,2,3,4$. On the remaining seven run the real reference game independently once and ignore its result. Return one there exactly when the extra row has zero column part and response of circular magnitude at most $E_0$. Its gap is $q^{-n}(1-(2E_0+1)/q)\ge\delta/2$ by (2). This uses the exact unconditioned row laws. Thus
\[
g(D_\mathrm{ref})\ge (11/64)(\epsilon_\mathrm{ref}-\eta)+(7/128)\delta
                   \ge (11/64)\epsilon_\mathrm{ref},
\]
since $12(63/64)\ge11$. This proves the reference bound. The nonzero statistical charges in (32) have been paid within the one-input inequality. They have not been asserted to vanish.

\subsection{\texorpdfstring{F\kern.05em r}{Fr}om a reference event to an arbitrary continuation}\label{sec:13.2}

\medskip\noindent\textbf{Lemma 20 (interactive replacement).} Fix any permitted controller, auxiliary register and continuation. The replacement of \S\,6 preserves the joint final state on the specified observable and audit registers. The replacement of \S\,7 changes the probability of any efficient binary effect by exactly the signed quantity (11) for its associated comparison. These statements permit additional initial-role exposures throughout the lifetime.

\medskip\noindent\textbf{Proof.} In the reference experiment run the generation simulator as the controller's prefix. It sees public dealer fields before displaying any of them. Register each initial exposure at its actual time and retain the private output internally until the real interface makes it or its consequences available. Suppress honest service before the generation cut. At that cut use the actual reference state and file. Thereafter forward the control choices and classical traffic, use the same coherent oracle once per invocation, and on each allowed initial-role exposure concatenate the reference records with the corresponding generation history of \S\,6. No honest continuation reads generation randomness except through this exposure interface. Drop the ability to answer new initial-role exposures upon retirement. The simulator neither disposes of adversarial memory nor resets a cap on a failed transfer.

Here is a state argument that also covers arbitrary quantum side information. Fix the underlying dealer outputs and audit, and a classical path of messages, requests and disclosure choices up to any point. Retain subnormalized quantum blocks, one for each classical path. Appending a classical answer with conditional probability $p_a$ multiplies the appropriate block by $p_a$. A controller instrument or a quantum call acts by its corresponding completely positive map on that block, tensored with identity on untouched reference registers. Future choices are indices of these blocks, without division by their traces. Conditional on the dealer data the hidden generation randomness has no effect on later honest maps except through disclosed records. Theorem 7 gives identical conditional answer kernels, including those of each later exposure. The continued honest preparations can be coupled identically, including the full classical data controlling (7). Thus induction on successive maps gives equality of each observable block after summing hidden generation variables. This argument compares the same honest state for every permitted future history. It does not require copying or reading an address, assuming product query states, or reusing the controller. Summing over the dealer data and the paths proves the exact claim.

For \S\,7 keep the same continuation, underlying dealer data and audit in every intermediate driver. At each step of the comparison the supplied instance gives precisely one of the two classical generation laws followed by these same interactive rules. The final effect probability is linear on the resulting states. The signed telescoping in Theorem 9 therefore applies to this effect, including any adaptive measurements before or after exposure. The simulated endpoint uses only the stipulated reference interface.\hfill$\square$

Apply Lemma 20 to \S\,4.2. The reference controller including its prefix is efficient and respects the lifetime cap. Its prefix uses no post-generation honest service and the reference reduction may run that prefix with the public genesis, projections and exact outputs on registered exposures. In particular the statistical estimates of \S\,11 do not grant the prefix any additional audit data. The inequalities of \S\,13.1 now give (1) and prove Theorem 1. The comparison at generation is made once for the \textbf{entire} continuation, including aborted attempts, all epochs and a possible terminal halt. It requires no hybrid per epoch.

If a single decision algorithm is desired also for the computational case, pad both inputs to the larger of (33) and $m_\mathrm{gen}$, put $K_0=d_2(64+11J_*)$, and choose one of $K_0$ equal slots. Use $64$ for $D_\mathrm{ref}$, $11J_*$ for $D_\mathrm{gen}$, and on unused slots run one independent experiment and return zero. From the signed inequalities $11p_\mathrm{real}\le64g(D_\mathrm{ref})+11J_*g(D_\mathrm{gen})$ follows $p_\mathrm{real}\le(K_0/11)|g(D)|$. Only one branch runs, with one copy of the auxiliary input. The additive expression (1) keeps the separate overhead visible.

\subsection{Resources}\label{sec:13.3}

A local signature, excluding its reconstructed record, takes
\[
9h\ell(2B_J)+b_\tau M+
 J_c\big(MP+M+MP\ell(2(B-1))+MkP\ell(8ks+1)\big)
\]
bits by counting the fields of \S\,8. Each part needs $kP$ seed bits and at most $256g$ trials of $MP\ell(2B)+2s^2MkP+64g$ bits. The projection list adds $256gJ_c M(h+MP)$ bits at genesis. A bank uses $2(b+h)h$ image bits and $(b+h)(b+4h)$ selected bits. A link contributes $t(t'-1+2m')+2m'+t$ local signatures. All costs, including unrolling and per-output formula expansion in the generator, are polynomial with large degrees. The comparison algorithms perform the honest bounded sampling, reversible calls, history simulation, matching and elimination explicitly. They use at most $4Q$ addresses for the private label list. The exhaustive kernels, sums over candidate views and projections in the statistical proofs are absent from their running time. These are asymptotic results.

\section{Individual authorization of a handover seal}\label{sec:14}

The authenticated service already determines when a child can be activated. There is a further question about the \textbf{offline file} if a relay could submit a seal on behalf of a silent old holder. We give a separate positive security guarantee for the exact dealer state of \S\,3.1. It does not require all other shares to remain hidden.

\medskip\noindent\textbf{Theorem 21 (individual seal authorization).}\label{thm:21} Fix one initial position $i$ independently of the fresh dealer draw. In the reference dealer experiment give an efficient machine the whole public output, the master $x$, the polynomial, all other private openings and, if desired, every dealer coin except the independent $L$-bit mask $r_i$ of (3). This includes the ordinary signing randomness for genesis. There is no further signing service of $i$. For any efficient interactive computation from these data, the probability of returning a verifying \textbf{seal} under $C_i$ on a proposed first child naming $i$ is at most $(64/11)|g(D_i)|$ for a single forward comparison with (33). The same holds for returning a complete verifying first-child file requiring that seal. The success event includes the designated exact parent and context.
\par\pagebreak
\medskip\noindent\textbf{Proof.} The test verifies the candidate record and the stated parent. Its sole issued record is the genesis record. The seal has a different operation name. Use the real label-collision selection of \S\,10 and its reversals and three signed transitions for this test. To check their hypotheses, the driver samples $x$, the polynomial, every mask and the entire local genesis algorithm. It returns all the stipulated data. When label or tag laws change, the raw $\rho,\tau$ themselves are the ordinary coins in the disclosed tape. No analysis sampling bits are disclosed. Conditional on the public record the remaining signing coins have their original law. Thus the reversal cost still bounds the joint data, and the programmed comparisons need no missing coin. The suffix exclusion applies to the one returned seal. Local computations by the machine are part of that machine, not additional issued preparations.

At the final comparison use Lemmas 10--12 on the unissued seal. A passing packet gives a relation on $W$. Otherwise the representative obtained under $C_i$ either differs from the actual $v_i$, giving a relation on $H$, or equals it. To bound the last event take the representative rule ignoring private monitors and the equality test. Fix all independent setup and all underlying randomness other than $r_i$. The sharing and $y_i$ are fixed independently of this mask. In the whole experiment the remaining dependence on $r_i$ is through $C_i=H(\bar y_i+pr_i)$ alone. In particular the genesis record reads that image, and the genesis witness is $x$, not the mask. The reversal, tag rule and displayed signing tapes can all be generated from this information. The resulting estimator of $r_i$ subtracts $\bar y_i$ and divides by $p$ on a valid candidate, abstaining otherwise. Its probabilities of guessing different masks for any fixed image sum to at most one. There are at most $2^h$ images of $2^L$ equiprobable masks. Unconditional equality therefore costs at most $2^{h-L}$, including for a quantum machine by the same conditioning on classical inputs. This argument uses no replacement of projected starts or private trials.

Consequently (32) holds with $(Q+1)\eta_x+\eta_\mathrm{bank}$ replaced by $2^{h-L}$, which is smaller. All selected relations have the bounds of \S\,11. The withheld-response tests and the selector of \S\,13.1 prove the inequality. A complete file supplies the seal by public parsing.\hfill$\square$

The theorem is about a designated private opening with no preexisting delegated signing data. It applies to the ideal dealer interface and to computations in which the only initial state read by honest continuation code is the specified ordinary output. Giving all parties some additional correlated secret state for later authorization would require its own argument. In particular the $f$-exposure simulation alone would not justify revealing $N-1$ generation histories.

\clearpage
\part*{Part II: Handover Impossibility and Communication Lower Bounds}
\addcontentsline{toc}{part}{Part II: Handover Impossibility and Communication Lower Bounds}

\section{Exact participation boundary for the unchanged handover}\label{sec:15}

\subsection{Which procedure is to be preserved?}\label{sec:15.1}

The following rules from \S\S\,\ref{sec:2}--\ref{sec:4} govern authorization independently of how the shares travel.

\begin{itemize}
\item An agreed attempt has a parent, number, \textbf{named} old $t$-subset $O$, new roster $I$, and new threshold $t'$. Each incoming position has a lifetime budget from before private receipt. Old and new budgets are distinct. Disjoint committees are legal.
\item Each incoming position must post its own head and sum-quotient signatures for the actual incoming image and the exact rows. All required checks must pass before lock. An authorized structural prefix is determined by this lock, including on a later halt.
\item After lock all $t$ members of $O$ must supply their seals on the exact child under their respective old head images. The old signing service is closed. Failure now means terminal halt, without retry, new service or rollback. Offline verification requires every one of these seals.
\item Exposure before an activation gives control of that activation. The role can be silent. An immutable absence cannot be converted by a different sender into a post from that role.
\end{itemize}

Call a transfer complete if the proposed child is authorized, honest incoming holders have their valid openings and the complete common verifying certificate is available, with the new service activated. Even dropping activation does not turn a missing required seal into a complete certificate. A pre-lock rejection never counts as delivery of an authorized child. A locked structure alone is not a certificate.

\subsection{An exact dichotomy}\label{sec:15.2}

\medskip\noindent\textbf{Theorem A (participation).} Fix a reachable honest parent, one agreed header and an admissible family of sets of positions which may deviate over this attempt. Allow unbounded computation, any number of extra sends for delivery or reconstruction, and any cryptographic assumptions. Require the authenticated tests and state changes just described. Suppose the promise on honest old active holders holds on the fault patterns in question. Then the worst-case probability of failure of the original procedure is exactly
\[
\max_{(B_o,B_i)\ \mathrm{admissible}}
 \mathbf{1}\{(B_o\cap O)\ne\varnothing\ \text{or}\ (B_i\cap I)\ne\varnothing\}.\tag{A}\label{eq:A}
\]
When this maximum is one it is a lower bound for \textbf{every} implementation retaining the required authenticated activations and transition rules. It is attained with a single missing slot if a singleton fault there is legal. On the zero side the original five stages suffice.

\medskip\noindent\textbf{Proof.} With no possible deviation in the required roles every required private link has honest endpoints. Every check, including a repaired opening when applicable, succeeds by the integer identities and deterministic signing correctness in \S\,8. All new evaluations lie on the sum polynomial, and its constant equals the old master by interpolation on $O$. Deviations outside the slots do not enter the procedure. This proves the zero side on every tape.

If a new required role can deviate, it can follow every preceding step honestly and omit its head post. All old holders can be honest. Either the attempt already failed, or the required post is absent and no child can lock. Reliable delivery of \textbf{all} old cells to \textbf{all} receivers does not change that result. If an old member of $O$ can deviate, choose it to follow the protocol through lock. In the original procedure all heads have then formed. Omit just its required seal. The child remains authorized and the certificate is incomplete. In any proposed implementation retaining these rules, either completion was already impossible or that authenticated absence prevents completion. The argument is pathwise, so the failure probability equals one. Pre-lock retries are outside this attempted output and cannot resolve the post-lock case. This proves (A).\hfill$\square$

In the common-budget specialization below each roster has cap $f$. A request for one transfer asks for the first successful transition from genesis, even if the realized count remains zero.

\medskip\noindent\textbf{Corollary A.1 (requested range).} For every $f\ge1,\ N\ge4f+1$, in particular $N\ge5f+1$, and every $f<t\le N$, choose a disjoint incoming roster of the same size with $f<t'\le N$. Use no old exposure and one incoming exposure. There are $N$ honest active old holders, meeting both the $t$ and $N-f$ promises, and at least $N-1$ honest incoming holders. The first omission in Theorem A applies. Hence the minimum guaranteed send count is $+\infty$, already at $E=1$. This is independent of any threshold-reconstruction inequality. At $f=0$ the withholding obstruction disappears.

Even exempting the incoming committee from faults does not suffice for $f<t\le N-1$. Take one old deviation in $O$ and $N-1\ge\max(t,N-f)$ honest old participants. The second omission applies. At $t=N$ the old-only example still satisfies the $N-f$ promise, but no longer the $t$-honest promise. The incoming-only example covers both. For the smallest illustrative high-roster instance take $N=6,f=1,t=t'=2,O=\{1,2\}$. An incoming omission leaves six honest old holders. A final omission by old 2 leaves five honest old holders and six formed honest new heads.

\medskip\noindent\textbf{Corollary A.2 (selection timing).} Even if the protocol can select $O$ after earlier availability messages, the old-only conclusion holds for $t\le N-1$ if the exact child naming $O$ is locked before the separate seal activations. Leave the old budget unused until that public cut, then expose one named member before its seal. There is such a cut because honest seals must use an already locked child and there is no simultaneous-exchange operation. The number of preceding messages is immaterial. Atomic honest sends do not make a whole committee's next batch atomic.

For comparison, suppose faults are static and the header is selected independently of the hidden faulty set of size $b$ among $m$ old roles. With reliable new roles the best worst-set completion probability against withholding, over distributions of the public header's $t$-subset, is
\[
\binom{m-b}t\big/\binom mt .\tag{B}\label{eq:B}
\]
Use zero for an impossible numerator. Average over a uniform $b$-set. Any fixed $t$-set is avoided with probability $\binom{m-t}b/\binom mb$, equal by factorial cancellation to (B). Some set gives no better probability. A uniform $t$-set attains (B) against each fixed set by (A). This is a statement about a distribution of agreed inputs, with no free random header primitive assumed by the construction. Adaptive choice after the header removes even this chance of avoiding one silent member.

\subsection{Consequences for simulation and offline verification}\label{sec:15.3}

\medskip\noindent\textbf{Corollary A.3.} In a comparison preserving the authenticated role inputs and public outcomes, a guaranteed-output service and the unchanged service have distinguishing distance one on the first pattern in A.1. Use the same authorized omission and test the public lock flag. In the old-only example test the complete-certificate flag. Both tests are deterministic and available before any future signing request. If a putative guarantee has error $\eta$, the distance is at least $1-\eta$.

This uses a comparison in which an instruction to withhold a required authenticated post is retained. If an ideal simulator is free to submit a different set of posts for controlled signers internally, this particular distance argument requires an observable record of the authenticated actions. Theorem A itself is a property of the real service and requires no simulator restriction.

\medskip\noindent\textbf{Theorem B (named seal with a relaxed transport rule).} Suppose an agreed header still names $O$, but a valid seal may arrive through any relay. Start at the reference signed genesis with the ordinary private states, no delegation, and no additional secret state for handover. Assume $1\le f<t\le N-1$, fix one designated old position $i\in O$ independently of the fresh dealer draw, let position $i$ be silent from the start of this attempt, and let all other roles be honest. For every efficient procedure with any polynomial number of sends the probability of producing the exact required offline certificate is at most
\[
(64/11)|g(D_i)|.
\]
The decision-input law for $D_i$ is that of \S\,2.2 (following Lemma~2), with sample length given by \eqref{eq:33}. Thus even the relaxed transport rule with these inputs cannot give high-probability availability under the stated signature assumption.

\medskip\noindent\textbf{Proof.} Fix $i$ in the agreed subset before the dealer coins. Simulate all other parties, all new roles and all channels using their ordinary dealer outputs and fresh independent coins. The absent party contributes no information. Theorem~21 grants even more data, including the master, polynomial and all other openings. From a completed file parse the required verifying seal at $i$, which is on a different record from genesis. The individual authorization inequality applies. There are $N-1$ honest old holders throughout.\hfill$\square$

Theorem A is unconditional, including for the actual generated histories. Theorem B makes a different, explicit assumption on available state. It would be invalid to infer B for a scheme giving other roles correlated authorization backups by invoking a simulator for $f$ exposures. The latter does not simulate a pool of $N-1$ generation histories. Conversely, the ability to deliver a share does not satisfy a required authenticated sender slot.

\subsection{Why error correction and earlier locking do not settle this specification}\label{sec:15.4}

Take independent degree-$(t'-1)$ polynomials with constants $a_i^O y_i$ for exactly $i\in O$. At any fixed nonzero incoming point and $t'>1$, the evaluations from different rows are independent uniform under exact fresh field sampling, even for fixed constants. This follows by varying the linear coefficient in each row. There is no polynomial in the \textbf{sender index} promised for the fresh evaluations. A missing term in this sum is undetermined by the other terms alone. Changing the set of interpolation nodes changes the weights bound by the row records. This calculation concerns the bare field samples. It makes no claim about a different jointly encoded transfer.

Even granting a perfect oracle for all missing cells leaves (A) unchanged. Moving lock to before actual honest head posts instead changes which structural prefixes are authorized on a stop. Changing to a quorum of substitutable seals, omitting head signatures of silent incoming roles, or giving the board authority to post on their behalf changes the public tests. The four winning conditions of the security game alone, abstracted away from its service and transition rules, would allow other protocol design questions. No lower bound of infinity is claimed for all such designs. In the specified service the boundary is participation, with both sides of (A) attained.

\subsection{A separate information bound if only the delivered shares matter}\label{sec:15.5}

There is also a restriction that uses neither sender-specific postings nor a fixed $O$. It concerns \textbf{perfect} consistency of the delivered shares with the original master on every tape, a stronger requirement than computational consistency except on a small event. We give it to separate the two readings of ``valid new share.''

\medskip\noindent\textbf{Theorem B.1 (distance required for deterministic reconstruction).} Let $m\ge 2b+1$ old positions have initial states $Z_i$ and common public input $P_\mathrm{pub}$, with no other secret state relevant to the protocol. The secret is $x$. For fixed public data, consider the supports of the vectors of all $m$ states for each possible secret. Suppose that for every execution with up to $b$ arbitrary old deviations, an all-honest disjoint new committee with fresh independent coins always obtains data from which a fixed map recovers the original $x$. Assume $m-b$ honest old holders suffice to trigger this requirement. Then, for any two different secrets, the two supports at a common public input must have Hamming distance \textbf{at least $2b+1$}. Equivalently every projection to $m-2b$ old positions together with the public input determines $x$ on the entire support. This necessary condition is sharp for determination from a state vector with $b$ errors.

\medskip\noindent\textbf{Proof.} Suppose two supported inputs with different secrets agree at a set $C$ of $m-2b$ old positions and have identical public input. Partition the other positions into $A,B$ of size $b$ each. Consider the common vector using the shared states on $C$, the first states on $A$ and the second on $B$. Fix the same local coins, message timing and incoming states throughout. In the first execution $B$ can perform the local algorithms from the second states. In the second execution $A$ can perform them from the first states. These actions use the positions' own channels. Every sent packet, even on private channels, is identical across the executions by induction on activations. The incoming data and common output are identical. They cannot reconstruct two different constants. This argument needs only possible tapes. With fixed finite state lengths the emulated initial strings can also be drawn independently with full support, so perfect correctness cannot be restored by requiring a uniform efficient choice of deviations.

Conversely, if different-secret supports have distance $2b+1$ or more, a received vector within $b$ of a supported word determines its secret uniquely by the triangle inequality. Exhaustive decoding suffices for this converse. It says nothing about privacy of transmitting all states or efficiency of distributed transfer.\hfill$\square$

\textbf{Application to ordinary signed-genesis dealer states.} Let $P_\mathrm{pub}$ include the verification key, structural genesis, signature and all projected starts. Let $Z_i=v_i$ be precisely the dealer-delivered private opening. For any fixed $C$ of size below $t$, this projection cannot determine the binary master on its support. Here is a short derivation using only the finite statistical lemmas of Part~I.

\begin{enumerate}
\item Use exact uniform positive polynomial coefficients for this support argument. Every resulting finite coefficient list also has positive probability under the capped rule. For each fixed $x$, the values at $C$ are independent uniform by interpolation. Sample their honest masks too. These states and their public images can therefore be drawn without $x$.
\item For the single signature replace the label by uniform with the conditional opening as in \S\,11.3, keeping the uniform tag. The cost is at most $\alpha$. The root at each predicate is now marginally uniform by Lemma 11, independently of the choice to use this single fixed list position. Apply Lemma 13 with all projected starts at total cost at most $J_c(P\alpha_D+2^{-16g})$, where $P$ here is the plane count of \S\,2.2. The resulting public signature rule uses the record and $U$ alone given setup and label data.
\item Replace the remaining $m-|C|$ blinded images by uniform words at cost at most $m\mathcal L(h,L)$. This uses fresh masks, the fixed-$H$ translation bound (20) and invertibility of $p$ modulo $q$. Form all subsequent public data from the resulting images. The projection can now be sampled given only $U$ and independent setup.
\end{enumerate}

Consequently any estimator, even an unbounded one, has success probability under the exact coefficient law at most
\[
2^{h-L}+\alpha+J_c(P\alpha_D+2^{-16g})+m\mathcal L(h,L)<1.
\]
The first term follows by grouping guesses by the $2^h$ possible images of a uniform $L$-bit master. For the strict inequality use $m\le n\le g,\ P\le g^2,\ J_c\le g^{12},\ \alpha_D\le2^{-15g},\ \alpha=\mathcal L(h,L)\le2^{-14g},\ g\ge3072$. If the projection determined the master everywhere, a finite lookup table would have success one. Thus two different masters occur with the same projection, also on the capped support. This is an entropy argument and requires no efficient procedure for finding such a pair.

Take $b=f$ and $m-2f<t\le m-f$, for example $t=m-f$ at either roster bound. Theorem B.1 rules out any number of sends for perfect reconstruction from these ordinary states with $m-f$ honest holders, even if the protocol may choose its quorum and certificate freely. Indeed a consistent all-honest incoming sharing would reconstruct by interpolation. For bare degree-below-$t$ field evaluations the distance boundary is itself exact. Two polynomials with distinct constants agree at at most $t-1$ points, and the product with roots at any $t-1$ nonzero evaluation points attains that number against the zero polynomial. Thus unique correction of $f$ arbitrary state errors requires and suffices for $m\ge t+2f$ in this decoding problem.

This last bound alone does not cover smaller thresholds, consistency with negligible error, or a protocol reading extra distributed generation state. The authenticated participation result covers every threshold of the unchanged game independently of this argument.

\section{\texorpdfstring{T\kern.045em w}{Tw}o sends on an ideal board}\label{sec:16}

Consider setup-free generation with independent tapes $T_i$, public parameters, arbitrary private packets and a deterministic efficient reader of the closed public board; as in Cleve's coin-flipping lower bound~\cite{Cle86}, we track the bias of a single balanced output bit. Take the sign $F=+1$ or $-1$ of a balanced key bit, for instance the low bit of $H_{11}$ at the public reader's output. Give the reader a fixed sign on malformed input. This is a public-reader result. A guarantee of delivery with unbiased public output implies zero mean. With absolute delivery-score mean $u$ and total reader or delivery error $\nu$ one may use $e=u+2\nu$ as a bound on absolute reader mean. Let $P_i=P_i(T_i)$ be the first public slot, including any absence. Honest first-batch slots are local functions of independent tapes.

\medskip\noindent\textbf{Theorem C.} Suppose $f\ge2$, and the absolute reader means under the choices in this proof are at most $e$. For a protocol using at most two sends,
\[
\frac{1-e^2}{2}\le N(1+4N(N-1))e .\tag{C}\label{eq:C}
\]
The choices are efficient if an honest tape can be efficiently sampled conditional on its first public slot on honest support. Under an unbiased output requirement against arbitrary deviations no computational condition on that sampler is needed.

\medskip\noindent\textbf{Proof.} Pad shorter protocols to two sends. A rushing last sender or pair able to compute two choices of its final public slots can evaluate both reader signs on seeing the other posts. Always taking the larger sign and always the smaller gives a difference of means twice the chance of different signs. This chance is at most $e$. Both policies have the same prefix. Private final packets are irrelevant to the reader.

For fixed $i$, run honest tapes, suppress the last public slot of $i$, then omit the private first packets of $i$ to the $N-1$ other recipients one by one. Each of these $N$ steps changes the sign with probability at most $e$. For suppression use the preceding variation argument controlling $i$. For a private omission to $j$ control $i,j$ with the indicated prefix. Suppress $i$'s final public slot. Only $j$'s last public slot can change because first sends use no first receipts. The pair knows both versions of that receipt and can compute the two last choices. This argument leaves $P_i$ unchanged throughout. The final reader value depends only on $P_i,T_{-i}$. Mathematically resampling $T_i'$ from its conditional law at $P_i$ leaves that endpoint unchanged, hence
\[
\Pr[F(T)\ne F(T_{-i},T_i')]\le2Ne .\tag{D}\label{eq:D}
\]
Here $F(T)$ denotes the honest sign. This part has used no conditional sampler algorithm.

Now let a rushing first sender $i$ sample two independent honest candidate tapes. Seeing $P_{-i}$, draw fresh tapes for the others conditional on their respective public slots and predict the two whole honest signs with these same replacement tapes. Choose the candidate of larger predicted sign in one policy and smaller in the other, using the first on ties. In either case send all actual messages of the chosen tape, using the actual incoming private traffic when needed. This is possible before closing the first batch.

For either candidate the prediction is wrong with probability at most $2N(N-1)e$, by replacing the other tapes successively via (D). Every intermediate vector has the honest product law. With unequal predictions the predicted gap is two and each wrong prediction can reduce it by at most two. On ties the actual gap is zero. The actual mean difference is at most $2e$, so the predictions differ with probability at most $(1+4N(N-1))e$. The replacement tapes marginally have the honest product law independent of both candidates. This is therefore the chance of a sign change under an \textbf{unconditional} resampling of tape $i$. Resample all tapes successively. The endpoints are independent with disagreement probability $(1-(\mathbb E F)^2)/2$. A union bound proves (C). For arbitrary controllers the conditional samples exist by finite enumeration. For exact zero means it also suffices that all deterministic choices have zero mean, since mixtures preserve zero.\hfill$\square$

For a uniform efficient family avoid any worst-index advice. Put $N'=2^{\ell(N)}$ and let $d_i$ sum the sign-change probabilities over the $N$ blanking steps at $i$. The two policies on padded uniform indices for $i$ and step, acting identically on padding, give $\sum_i d_i\le(N')^2 e$. Prediction error for candidate $i$ is at most $2\sum_{j\ne i}d_j$. The two policies with padded uniform rushing position therefore bound the sum of unconditional changes by $N'e+4(N-1)(N')^2e$. This still excludes negligible error on polynomial rosters. A private-only first send has the required efficient sampler. In particular the short generator satisfies both the exact output-law version and this efficient version. Its view comparison is computational.

\medskip\noindent\textbf{Theorem D (statistical online comparison).} Even without an efficient conditional sampler, suppose the honest joint law of the sign and first public slots is within distance $\xi_i$ of a law in which $P_i$ has its honest marginal independently of $(F,P_{-i})$, for every $i$. Under the same last-batch mean bounds and honest mean bound,
\[
(1-e)/2\le2N^2e+2\sum_i\xi_i .\tag{E}\label{eq:E}
\]

\medskip\noindent\textbf{Proof.} Given $P=(P_i)_i$ the conditional law of all tapes is a product. Take two independent conditional draws. Replacing tapes one at a time by (D) bounds their sign disagreement by $2N^2e$. For conditional positive mass $u$, the best deterministic prediction from $P$ has error $\min(u,1-u)\le2u(1-u)$. Thus some mathematical predictor has error at most $2N^2e$. It need never run in an efficient experiment.

Let $R_i$ replace slot $i$ independently by its honest marginal. This fixes the comparison law in the hypothesis, so the real law $\mu$ obeys $\mathrm{TV}(\mu,R_i\mu)\le2\xi_i$ by the triangle inequality and contraction under random maps. The replacements commute. Telescoping gives distance at most $2\sum_i\xi_i$ to the product of the real sign marginal and the joint honest public-slot marginal. On this product every predictor errs with probability at least $(1-e)/2$. Apply the distance bound to the predictor's error event.\hfill$\square$

The hypothesis follows from a statistical online dealer comparison in which a passive $i$ acts last in the first batch, generating its fresh honest coins only after receiving the other public slots. The simulator must supply those slots without reading these future coins. The independent ideal sign and those slots are then jointly independent of $P_i$. If stops are allowed, assume real stop mass $\nu_i$, statistical distance $\sigma_i$ after projecting stops to a common symbol, and agreement of the reader and delivered sign on success. There is common successful mass at least $1-\nu_i-\sigma_i$. Complete ideal stops with the ideal sign, previous other slots or defaults, and a fresh honest $P_i$ when the controller had not yet acted. Retain its already generated first slot on later stops. The independence holds before conditioning on success. Completing stops preserves the common success mass, so $\xi_i\le\nu_i+\sigma_i$. Reader errors may be added. For growing rosters use $2(N')^2e$ in place of $2N^2e$ and the padded uniform passive index retained in the statistical test. Distance on its disjoint index slices is the weighted sum of conditional distances, giving $\sum_i\xi_i\le N'(\nu+\sigma)$.

These conclusions distinguish exact unbiased outputs, statistical comparison and computational view comparison. A computational-only bound on bias and simulation with arbitrary unsamplable first public messages does not by itself give the predictor or the total-variation hypothesis. There is no unrestricted computational two-send lower bound implicit in (C) or (E).

\textbf{Decoding boundary.} In the separate model where the only evidence for a degree-$d$ polynomial is $N$ evaluation symbols with up to $f$ errors at different nonzero nodes, its constant is always uniquely decodable exactly for $N\ge d+2f+1$. Sufficiency follows by the root bound on the $N-2f$ common points. For necessity compare zero to the polynomial with roots at $\min(d,N)$ chosen nodes, product of the corresponding linear factors. Its constant is nonzero. At $N\le d+2f$ split the differing positions into two sets of size at most $f$ and take the values of each word on one set. This received vector is compatible with both. This gives the sharp $5f+1$ and $4f+1$ boundaries for the cubic and quadratic releases, respectively, without excluding other kinds of evidence.

\section{A P2P omission path}\label{sec:17}

There is no board in \S\S\,17--18. Parties start with independent tapes and a fixed roster. A controlled sender can omit a directed packet without changing its other packets. No observer sees all honest-to-honest traffic. For the edit recursion take $R\ge1$ and pad early finishes to $R$ sends with results retained. At $R=0$, each outcome depends only on that party's independent local tape. Switch one tape at a time without marking anyone. This gives $B+1$ vertices for $B=N$ parties, with at most one outcome changed at each step. Use final honesty when scoring, even for an earlier finish. A controller with a participant running its honest algorithm may receive its last packets and determine its own prospective result while still able to expose one other party before the scored final honest set is frozen. For example the controlled party can rush at the final activation after the honest bundles addressed to it are irrevocable. This timing is needed for \S\,18.

\medskip\noindent\textbf{Lemma E.} For $B=N$ parties there is a fixed list of coupled executions from all-honest first tapes to independent all-honest second tapes. At each vertex at most $R$ positions are controlled. For every fixing of the two independent tapes per party, consecutive vectors of honest outcomes differ at at most one coordinate, using blanks for both abort and controlled positions. For fixed $R$ the list has polynomial length.

\medskip\noindent\textbf{Proof.} A vertex specifies which of each party's two tapes it uses, the marked controlled parties and which directed packets of marked senders are disabled. Each marked party runs its honest machine internally, recording the intended sends. Omit only the specified packets externally. Each vertex law is realized by a fixed controller.

For $R\ge1$, process each $s$ in turn. Mark it, disable all of its sends, switch its tape, undo the disabling in reverse order and unmark it. At the tape change no other party hears from it. A status change without a change in behavior affects just the status coordinate.

Define the disabling list on the last $k$ sends for a marked $s$. At entry $s$'s packets there are enabled and all other marked parties are silent throughout that interval. Process sends in decreasing order and other receivers $v$ in increasing order. If the packet has no subsequent round, drop it. Only $v$'s result can change. If $v$ is marked, drop it since it cannot propagate anything later. Otherwise with $j>0$ subsequent sends, mark $v$, recursively disable all its last $j$ sends, drop the packet $s\to v$, undo the recursion with this packet absent and unmark $v$. Every previously marked party including $s$ is silent in the shorter interval. The central drop is isolated and the induction for undoing applies to any earlier prefix. Same-round sends never use same-round receipts. The depth is at most $R$.

With $c$ marked positions the number of edits in this call is
\[
L_c(k)=B-1+\sum_{j=1}^{k-1}
       \big((c-1)+(B-c)(3+2L_{c+1}(j))\big).
\]
The first term handles the last batch. At earlier batches each marked receiver costs one edit, each other receiver two status edits, the drop and two recursive lengths. The full list has
\[
V=1+B(3+2L_1(R)) .\tag{F}\label{eq:F}
\]
For $B\ge3$, $L_c(k)+2\le(B+1)(2B-1)^{k-1}$ by induction, bounding a summand by $2(B-1)(L_{c+1}(j)+2)$ and summing the geometric series. Enumeration to a specified index thus takes polynomial time for fixed $R$.\hfill$\square$

\section{Quantitative P2P lower bound with selective abort}\label{sec:18}

For $1\le a<B$ let $K$ count final honest acceptances. Score $S_a=0$ if $K<a$, and otherwise the sign of the first accepting honest key in roster order. Charge disagreement separately. At $a=1$ a release means that at least one final honest party accepts. If the released bit is within $\delta$ of fair conditional on release, $|\mathbb E S_a|\le2\delta\Pr[K\ge a]$. Changing the rule on a bad event of mass $\beta$ costs at most $2\beta$ in expectation. A nonnegligible absolute score entails a nonnegligible release probability on the same subsequence.

Use the final exposure cut of \S\,\ref{sec:17} and take $V=B+1$ for zero sends. Let $\eta$ bound the all-honest failure probability of common delivery to everyone, and $\epsilon_0$ bound the absolute difference of the two all-honest common-success sign masses. Set $P=\binom B2,\ W=2^{\ell(V)},\ D=2^{\ell(P)}$. Let $\rho$ bound disagreement for a uniform padded vertex index, with honest play on padding. Let $\epsilon$ bound the two absolute score means of the policies in the proof.

\medskip\noindent\textbf{Theorem F.} If $R+2\le f$, then
\[
\frac{(1-\eta)^2-\epsilon_0^2}{2}
             \le W\rho+\frac{2WD\epsilon+2PW\rho}{\binom{a+1}2}.\tag{G}\label{eq:G}
\]

\medskip\noindent\textbf{Proof.} If the two all-honest success masses are $p_+,p_-$, the path endpoints have opposite successful signs with probability $2p_+p_-=((p_++p_-)^2-(p_+-p_-)^2)/2$, at least the left side. The probability of visiting any disagreement is at most the sum of the vertex probabilities, at most $W\rho$. On an agreeing path between opposite successes there must be a vertex with $K=a+1$. Otherwise $K$, changing by at most one per step, stays at least $a+2$, or an endpoint already has the required count. Adjacent vectors with at least $a+2$ acceptances have a common unchanged acceptance, forcing equal signs.

Independently sample a padded vertex and a padded unordered pair $i<j$. On padding or if either position is marked the two policies act identically. Otherwise control $i$ in addition to the marks, running its algorithm exactly honestly. It can determine its would-be result at the final cut. On its abort the policies agree. On its positive sign the positive policy leaves $j$ honest and the negative policy exposes $j$, without changing any packet. On a negative sign reverse the choices. The total cost is at most $R+2$ exposures.

For fixed tapes and a vertex where $i$ would have accepted, the score difference is its sign times
\[
S_a(\text{remove }i)-S_a(\text{remove }i,j).
\]
On an agreeing vector this equals one precisely when both would accept and $K=a+1$, and zero otherwise. Thus the sum over pairs on the agreeing boundary is $\binom{a+1}2$, zero elsewhere on agreeing vectors, and at least $-2P$ on disagreement. Averaging and bounding the difference of means by $2\epsilon$ yields
\[
\binom{a+1}2\sum_v\Pr_v[K=a+1,\ \text{agreement}]
                     \le2WD\epsilon+2PW\rho .
\]
The sum bounds the probability of any such visit in the path coupling. Combining the bounds proves (G). The policies do not choose the vertex or pair by inspecting hidden tapes.\hfill$\square$

At $a=1$, the coefficients given by (F)--(G) include the following finite examples. The floors assume $\eta=\rho=\epsilon_0=0$.

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rlrrrr@{}}
\toprule
\textbf{$R$} & \textbf{$B,f,t$} & \textbf{$V$} & \textbf{coefficient of $\rho$} & \textbf{coefficient of $\epsilon$} & \textbf{floor on $\epsilon$} \\
\midrule
5 & 15,7,8 & 215072386 & 56639881216 & 68719476736 & $2^{-37}$ \\
7 & 19,9,10 & 801197869918 & 377132488327168 & 562949953421312 & $2^{-50}$ \\
\bottomrule
\end{tabular}
\end{center}

These examples concern the P2P lower bound, not the size hypothesis of the board construction. Equation (G) applies equally to $B\ge5f+1$. With high all-honest delivery, negligible disagreement and negligible honest bias, the left side stays bounded away from zero. For fixed $R$ and growing $f$ with polynomial $B$, the multipliers are polynomial. Under final-honesty scoring and the last exposure cut, negligible conditional bias for both policies would therefore contradict (G). For finite zero error it requires $R\ge f-1$, with zero sends excluded by independence. The estimate with growing $R$ does not imply a linear bound for negligible errors. The exclusion of constant rounds uses neither a broadcast lower bound nor restrictions on which honest parties can abort. On the ideal board the central single-recipient drop in Lemma E is illegal.

For context, if a candidate has law $\mu$, release probability $b(k)$ given candidate $k$, and $p=\mathbb E_\mu b>0$, then conditioning gives $\mathrm{TV}(\mu_\mathrm{released},\mu)=\mathbb E_\mu|b-p|/(2p)\le1-p$. The two parts of $b-p$ have equal expectations and $(b-p)_+\le(1-p)b$. Indicator policies attain equality. A simulation allowing a disclosed-candidate veto therefore does not entail the hypothesis of Theorem F.

\section{\texorpdfstring{F\kern.05em r}{Fr}esh response signing}\label{sec:19}

The public combiner of \S\,4.1 includes the exact ordered responses on a fixed quorum. It checks, without replacing or normalizing, the actual contribution bytes. For a fresh message and no preissued approvals a public combiner cannot use zero message-dependent sends. Otherwise a party with public data alone could produce a valid new-message signature with no eligible response, contrary to the below-threshold condition. With a mandated preliminary nonce and a message chosen afterward, this requires a second send. The board algorithms in \S\,4.1 meet these two schedule bounds. They do not imply that every signature primitive needs preliminary nonces.

For the P2P bound, a prefix is the complete coupled state immediately before the required
signer's fresh response, including the common view, all prior coins and traffic, and all
other parties' remaining randomness. Conditional on this state the two preparations of
that signer use independent fresh draws. Agreement concerns the exact ordered bytes.

\medskip\noindent\textbf{Theorem G (identical bytes on P2P acceptance).} Suppose there are two honest recipients and one controllable required signer, all-honest failure probability at most $\eta_B$, and a last-send fresh response whose conditional collision probability on valid prefixes is at most $\kappa$. If the response send is last, disagreement of two honestly accepting recipients has probability at least
\[
1-2\eta_B-\kappa .
\]
In our signing interface (\S\,4.1) one may take $\kappa=2^{-(b+4h)}$ at fixed positive view width $b$.

\medskip\noindent\textbf{Proof.} Couple two complete honest executions using identical tapes except for two independent fresh preparations of that signer. Use their common genuine prefix. Send the first resulting final packet to one honest recipient and the second to the other. Each sees its own marginal of the respective complete honest execution, since no other last send can depend on the changed receipt. Outside the union of the two honest failure events both output the required respective byte vectors. A collision on a valid prefix costs at most $\kappa$. In \eqref{eq:6} a fixed raw view-bit position selects an independent fresh $b+4h$ bit string and the contribution includes it literally. The collision bound follows without a property of the point digest. For variable width condition on the prefix or use a common upper bound.\hfill$\square$

\textbf{Matching selective protocols.} Use reliable authenticated P2P links and retain the rule of \S\,4.1 that an actual response counts even when later rejected.

\begin{itemize}
\item With an agreed view send each contribution identically to all. Then send everyone the complete ordered vector received, including the sender's local entry and canonical absences. Accept only on all required valid contributions and all echo vectors present and identical to one's own. Two acceptors compare with a common honest echo, hence agree byte for byte.
\item With a mandated nonce batch send each nonce identically to all, then fix the message. On a complete syntactically valid local nonce view with a matching live handle, answer once on that view, send the nonce vector and contribution identically to everyone and close the handle. On failure send stop and close. Finally echo the complete second packet vector. Require that the recipient proceeded, all echoes are present and identical to its vector, every required packet carries the same nonce vector matching its own, and all checks pass. Any accepting vector contains the honest senders' actual responses with their local views. A common honest echo forces equality of every packet, even those supplied by corrupt members.
\end{itemize}

All-honest executions have the prescribed response law. This uses the game permitting singleton eligibility at locally supplied syntactic views, charging responses even if the views are later found inconsistent. There is no public attribution of private nonreceipt. The counts are two and three sends. Theorem G excludes one and two, respectively, when two honest recipients must agree on the exact ordered bytes, one required signer is controllable, and $1-2\eta_B-\kappa$ exceeds the allowed disagreement. The nonce schedule fixes the message only after the nonce batch. The claim would change if the prior phase already fixed the response, if only semantic verification were required, or if the two honest recipients did not exist.

\subsection{Scope of the boundaries and finite verification}\label{sec:19.1}

The signing bounds presume that the quorum participates. In handover the distinction
between lock and completion matters even when all shares arrive. Theorem~A treats the silent
role, while Theorem~21 treats the possibility of supplying its seal from ordinary dealer data.

The deterministic program \texttt{verify.py} runs $25$ finite groups using exact integer,
rational and finite-field arithmetic. It checks particular parameters and schedules, omission
paths, reader and acceptance identities, polynomial recovery, packet equations, projected
trials, small coherent calls and matching instances. The disclosure tests give exact histograms
for selected $\mathbb{F}_4$ disclosure views and finite rank and completion checks for one
$\mathbb{F}_8$ and two $\mathbb{F}_{16}$ disclosures. Over $\mathbb{F}_4$ the ciphertext is
a field analogue of a bit pad. In one test the transcript determines the next disclosure.
The fixed quadratic selector word is checked at both indices, separately from the cubic
word's completion histogram. These tests cover neither a joint selector and subsequent
output transcript nor all adaptive histories. Some checks compare cardinalities or verify
consistency of supplied data. The quantified security proofs are analytic, and the program
does not establish the decision assumption.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and
proof strategy, reviewed and revised the manuscript, and take responsibility for the content of
the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification
scripting, and manuscript preparation.

\clearpage
\phantomsection

\end{document}